\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=.96in,vmargin=.87in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{35465A}
\definecolor{sea}{HTML}{006D65}
\definecolor{blueink}{HTML}{214F8A}
\definecolor{clay}{HTML}{A74B1E}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={Machine-Checked Bounds Below 8/3 and Direct Movable-Spine Optimization for Tuza's Conjecture},
  pdfauthor={Matthew Teschke}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\code}[1]{\texttt{\small\detokenize{#1}}}

\tikzset{pt/.style={circle,fill=ink,inner sep=1.65pt},
  gate/.style={sea,line width=1.15pt},
  single/.style={blueink,line width=1.2pt},
  spine/.style={ink,line width=1.8pt},
  rededge/.style={clay,dashed,line width=1pt},
  panel/.style={font=\small\bfseries,text=ink},
  tag/.style={font=\small,text=ink}}
\title{Machine-Checked Bounds Below $8/3$ and Direct\\
 Movable-Spine Optimization for Tuza's Conjecture}
\author{Matthew Teschke}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
Let $\nu$ be the maximum number of edge-disjoint triangles in a
finite simple graph, and $\tau$ the fewest edges meeting all its
triangles. We prove $221353\tau\le590274\nu$ in Lean~4, starting
from the graph definitions. This gives $3\tau<8\nu$ whenever the graph
has a triangle. The key saving comes from fixing every book spine
and omitting one repair on a prescribed coloring of at most fourteen
vertices. A second proof allows more spines to move and coordinates
omissions using a triangle-free graph. It gives factors $382/151$
in general and $141/56$ when four-cliques share no edge.
When four-cliques share no vertex, a correlated coloring gives $27/11$.
We determine two limits of the cost estimates and construct graphs
on which even a maximum matching of block edges saves a vanishing
amount per block.
\end{abstract}

\section{How much does a four-clique cost?}

Choose as many pairwise edge-disjoint triangles as possible in a finite
simple graph $G$. Their $3\nu$ edges meet every triangle, so
$\nu\le\tau\le3\nu$. Tuza's conjecture, posed at Eger in 1981
\cite{eger,tuza}, asks whether $\tau\le2\nu$. A four-clique attains
equality. One can pack just one of its faces, and two opposite edges
meet all four. Yet a random two-coloring leaves on average \emph{three}
monochromatic edges in the clique. The extra edge is expensive when
many four-cliques occur. Our proofs differ in how they pay for it.

\begin{theorem}\label{th:lean}
Every finite simple graph satisfies
\[
 221353\,\tau\le590274\,\nu,\qquad
 \frac{590274}{221353}=\frac83-\frac{2}{664059}.
\]
In particular $3\tau<8\nu$ if $\nu>0$.
\end{theorem}

Call a graph \emph{separated} if no two distinct copies of $K_4$
share an edge. They may still meet at a vertex.

\begin{theorem}\label{th:direct}
If $\nu>0$, then $151\tau+1\le382\nu$. If in addition $G$ is
separated, then $56\tau+1\le141\nu$.
The two necessary tests of Section~\ref{sec:limits} impose respective
factor floors $43/17$ and $214/85$ on the specified cost estimates.
\end{theorem}

\begin{theorem}\label{th:matched}
If the four-cliques of $G$ are pairwise vertex-disjoint, then
$11\tau\le27\nu$. There are also separated graphs with
$c\to\infty$ four-cliques, all blocks of an optimal family for the
score $3s+4a+5c$ defined below, in which every block edge belongs to
an external triangle and every matching of edges has size $o(c)$.
\end{theorem}

When $\nu=0$, also $\tau=0$. Here and below a strict factor refers
to $\nu>0$. The proof checks in the table distinguish the universal
graph statements from calculations used in their proofs.

\begin{center}
\small
\begin{tabular}{@{}clll@{}}
\toprule
Theorem & Scope and factor & Main device & Verification\\
\midrule
1 & All, $590274/221353$ & Four covers & Lean~4 throughout\\
2 & All, $382/151$ & Movable spines & Human proof, Lean rows\\
  & Separated, $141/56$ & Conditional omissions & and exact finite tests\\
3 & Vertex-disjoint, $27/11$ & Matched colors & Human proof, exact tests\\
  & Separated, $o(c)$ & Layered copies & Human proof, exact tests\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Comparison with earlier work.}
Writing $\nu^*=\tau^*$ for the common optimum of the fractional
packing and covering linear programs with unit edge capacities,
Krivelevich \cite{kriv} proved $\tau\le2\nu^*$ and $\tau^*=\nu^*\le2\nu$.
Haxell \cite{hax} obtained $66/23$ for the integral problem. Our classification by the edges that a triangle shares with
a packing is related to the local attachment types of Chalermsook,
Khuller, Sukprasert and Uniyal \cite{cksu}. For maximum degree at most
ten, hence also through order eleven, Kandasamy \cite{kand} gives
the conjectured factor two.

Recent preprints give $63/22$ (Yi \cite{yi}), $165/59$ (Wang
\cite{wang}) and, on December 8, 2026, $8/3$ (Vuong \cite{vuong}).
Sichen Wang also formalized his proof in Lean~4. An unrefereed preprint
of Song \cite{song} reports $27\tau+c_\Delta\le72\nu$ (implying
$3\tau<8\nu$ whenever a triangle exists, without a fixed uniform margin
for arbitrary graphs, and leaving upstream geometric lemmas outside
Lean). Theorem~\ref{th:lean} lowers Wang's formalized factor by about
$0.130$ and crosses Vuong's $8/3$ by a uniform, much smaller margin
with an end-to-end Lean~4 proof. The longer argument gives
$382/151=2.529801\ldots$ and $141/56=2.517857\ldots$.

Shi's unrefereed preprint of December 24, 2026 \cite{shi} proposes
$20\tau\le49\nu-\gamma\sqrt{\nu}$ for an absolute $\gamma>0$.
If correct, Shi's proposed $49/20=2.45$ beats all three numerical
factors in this paper, including $27/11=49/20+1/220$ in
Theorem~\ref{th:matched}.
Shi scores a book at four points and can change its orientation
inside a free four-clique at the same score. Our direct proof reserves
all six edges of a block for five points. Giving up an edge then costs
a point. We prove all exchanges and cover estimates independently
of Shi's result.

\paragraph{Organization.}
Sections~\ref{sec:tiles} and~\ref{sec:four} give the complete argument
formalized for Theorem~\ref{th:lean}. We restart the optimization in
Section~\ref{sec:release}. The central question for the new score is
when omitting an edge in one cover can finance an extra purchase in
another. Section~\ref{sec:prices} gives the four prices before we
analyze their interactions. Section~\ref{sec:sum} combines them.
The matched coloring and the construction in
Sections~\ref{sec:vertex} and~\ref{sec:layers} can be read separately
after the basic exchanges.

\section{Books, donations and contacts}\label{sec:tiles}

A \emph{single} is a triangle. A \emph{book} $uv[x,y]$ consists of
two pages $uvx,uvy$ sharing the \emph{spine} $uv$. Its four other
edges are \emph{gates}. The \emph{tip pair} $xy$ is outside the
book, whether or not it belongs to $G$. A \emph{block} is a whole
four-clique. A family consists of $s$ singles, $a$ books and $c$
blocks with disjoint edge sets. They may share vertices. Keeping
one triangle from each gives
\[
                     d:=\nu-s-a-c\ge0 .
\]
Use the letters $\mathrm S,\mathrm B,\mathrm P,\mathrm K,\mathrm R$
for edges of singles, spines, gates, block edges and unused edges,
respectively. We call unused edges red. A red triangle is one with at least one red edge.
A string of letters describes a triangle up to order. A purchase puts an edge into a cover.
Repeated purchases cost at most the sum of their charges.

For this section and the next, maximize
\[
                         29s+39a+47c .
\]
There is no tie-breaking rule. A gate can be released for ten points
by keeping the other page. Deleting a block edge leaves a book and
costs eight. Extending a single to a book earns ten. A red tip pair
is impossible since it would complete a block. In particular every
triangle with red meets each object in at most one edge. Two gates
from one book would force the spine or tip pair, and two edges of a
single or block force an internal triangle.

\subsection{Moving a spine}

Fix two opposite edges of each block. Let $p$ count distinct gates
which are tip pairs of books, and $z$ distinct block edges with this
property outside the fixed pairs. For each such edge choose one
recipient book having it as tip pair. The object supplying the edge
is the donor. Mark one such gift per donor, with $m$ marks in total.
The chosen recipients are distinct, and each donor has at most four
eligible edges. Hence
\begin{equation}\label{eq:donors}
                    p+z\le4m,\qquad p+z\le a .
\end{equation}
A marked spine is movable. Call it $U$ for a book donor and $V$ for
a block donor. Both its endpoints lie outside the donor. Indeed each
other donor vertex sees at least one endpoint of the gift by a donor
edge, which the recipient would have to use as a gate.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \dx/\kind in {0/U,7.55/V}{
\begin{scope}[shift={(\dx,0)}]
\coordinate (x) at (2.32,1.95);
\coordinate (y) at (2.32,.18);
\coordinate (u) at (4.1,1.95);
\coordinate (v) at (4.1,.18);
\coordinate (r) at (.35,1.95);
\coordinate (s) at (.35,.18);
\draw[gate] (x)--(u)--(y)--(v)--cycle;
\draw[ink] (r)--(s)--(x)--(r)--(y);
\ifdim\dx pt>0pt \draw[ink] (s)--(y);\else \draw[spine] (r)--(x);\fi
\draw[spine] (u)--(v);
\draw[clay,line width=1.7pt] (x)--(y);
\draw[-{Stealth},clay,line width=.85pt] (3.96,1.13) to[bend right=22]
 node[midway,above,fill=white,inner sep=1pt] {$\kind$} (2.46,1.13);
\foreach \p in {x,y,u,v,r,s}{\node[pt] at (\p) {};}
\foreach \p in {x,u}{\node[above] at (\p) {$\p$};}
\foreach \p in {y,v}{\node[below] at (\p) {$\p$};}
\ifdim\dx pt>0pt
\node[panel] at (2.23,2.8) {Block donor};
\node[tag] at (5.41,1.36) {$47-39=8$};
\else
\node[panel] at (2.23,2.8) {Book donor};
\node[tag] at (5.41,1.36) {$39-29=10$};
\fi
\node[tag] at (5.41,.80) {release cost};
\end{scope}}
\end{tikzpicture}
\caption{The four green gates stay in place. The recipient exchanges
$uv$ for $xy$ (orange). With score $29s+39a+47c$, its rotation
costs zero and the donor pays only for releasing $xy$.}
\label{fig:donor}
\end{figure}

To free $uv$, rotate $uv[x,y]$ to $xy[u,v]$ as in Figure~\ref{fig:donor}. We may do this for
any subset of marks simultaneously. Allocate each requested gift to
its recipient, rotate the recipients, and trim each donor at the
edge it gives away. A book that also receives retains the triangle
on its new spine avoiding the outgoing gate. Thus each donation
costs at most ten, even on a cycle. Every new spine belongs to the
old spines, the block edges or the assigned gifts.

\subsection{The two edges that suffice for repairs}

Declare either all marked spines movable or none of them. A red
triangle avoiding the compulsory spines must meet a single. Otherwise
release its at most two used edges, rotating as needed, and insert it
for a gain of at least $29-20$. A donor of a requested spine cannot
supply another edge of that triangle, by endpoint avoidance.
Two reds at a single would extend it to a book. A single, a block
edge and a red would do the same for a gain $10-8$. Thus every
remaining red triangle has one red, at least one single edge and
no block edge.

Call such a triangle a \emph{contact} at each single edge it uses.
That edge is a \emph{demand}, the single its \emph{owner}, and the
opposite vertex the contact's \emph{tip}. On distinct demands of one
owner two contacts intersect in an edge only if they have the same red.
Indeed the tips would have to agree. If the common edge were nonred,
the two other edges from that tip to the owner would give two reds
at a single.

\begin{lemma}\label{lem:centers}
At each owner all contacts can be met by at most two edges, each
either a demand of that owner or a red edge.
\end{lemma}
\begin{proof}
We first record how to insert edge-disjoint triangles each meeting
at most one currently used edge and avoiding spines and blocks.
A free triangle earns 29. A single hit extends that single for ten,
and a gate hit permits a shrink followed by insertion for $29-10$.
In each case the only new occupied edges or new spines lie in the
triangle processed. Thus the rule can be iterated.

Suppose three disjoint contacts occur at an owner. Remove it for 29
and rotate just the spines they request. No contact can use a requested
gift. Otherwise the owner would contain a vertex of the spine and
one of its gift, whose connecting edge is a gate. Each contact now
meets at most one used edge and avoids all spines and blocks.
A contact using a released spine is free, so its return also pays
the donation. The net return is at least $3\cdot10>29$.

Index contacts by demand row and red column. Distinct representatives
of three rows would give the forbidden triple. If a row is empty take
the others. If at most two columns occur take them. Otherwise two
rows must consist of the same single column, and that column and the
remaining row suffice. To see the assertion, fix a singleton if one
exists and delete its value from the other lists. Failure now requires
an empty list or two identical singletons. In the absence of any
singleton, choose distinct values on two rows. If these exhaust the
third, move one choice to a third value and use its old value there.
\end{proof}

\section{Four covers below eight thirds}\label{sec:four}

In a cut, color vertices independently with two equally likely colors.
Every triangle has a monochromatic edge. Buying monochromatic edges
of a specified set therefore covers all triangles in that set at half
the cost in expectation. We add compulsory purchases and repair the
remaining red triangles. Every outcome is a cover, so its expected
cost bounds $\tau$.

\paragraph{Movable spines.}
Buy all compulsory spines and every monochromatic used edge.
For each owner take the two choices of Lemma~\ref{lem:centers},
buying each only when it lies on a still unhit contact there.
A demand is needed only when crossing and a red only when
monochromatic. This costs at most one per owner in expectation.
Since $a-m$ spines are compulsory, we obtain
\[
       \tau\le(3s+5a+6c+a-m)/2+s
             =5s/2+3a+3c-m/2 .
\]

\paragraph{Fixed spines.}
Recompute the contacts with every spine compulsory. Call a single
heavy if at least two of its demands have at least thirteen contacts
each, and let $L$ count the other, light singles. A light single
costs at most $1-2^{-14}$ in repairs. If there are fewer than two
choices this is immediate. Otherwise one choice is red or a demand
with at most twelve contacts. For a red choice make its endpoints
and the whole single the same color. The red is charged in the
half-cost estimate but all demands are covered. For a short demand
$ab$ give $a,b$ different prescribed colors. Color each tip like the
endpoint joined to it by the other used edge of that contact.
This prescribes at most fourteen vertices, makes $ab$ crossing and
leaves no repair there. In either case at least a $2^{-14}$ fraction
of colorings save one charged purchase. Hence
\[
                   \tau\le5s/2+3a+3c-L/16384 .
\]

\paragraph{A smaller cut.}
A heavy single has an uncontacted third edge, its \emph{blank}.
Otherwise choose a contact there, then one on each long list,
avoiding all previously chosen reds. This contradicts Lemma~\ref{lem:centers}.
Buy all spines, the two fixed edges per block, the $z$ additional
tip pairs in blocks and all single edges except heavy blanks.
This covers all red triangles and all internal block faces.

\begin{lemma}\label{lem:small}
Every remaining triangle avoids block edges.
\end{lemma}
\begin{proof}
Suppose $T$ still uses a block edge. It meets each object at most
once, since repeated gates would force a spine or a block tip pair
already paid. Let $k\le2$ be the number of singles it touches.
Drop those singles and release its other edges. At least one release
costs only eight, so the total cost is at most
$29k+10(3-k)-2=28+19k$.

Insert $T$. The other $2k$ demands of the deleted singles each have
at least thirteen contacts. Choose a contact on each, avoiding $T$,
the previous choices and all still unprocessed demands. After $i$
choices at most $3+3i+(2k-i-1)\le12$ edges are forbidden, and each
rules out at most one triangle on the current demand. Each chosen
contact now meets at most one used edge and avoids spines and blocks.
In particular a new spine from a trimmed block lies inside the old
block. The insertion rule of Lemma~\ref{lem:centers} recovers at
least $29+20k$, a strict gain.
\end{proof}

Buy monochromatic gates and remaining blanks. The cost is at most
\[
       a+2c+z+2s+L+2a+(s-L)/2
           =5s/2+L/2+3a+2c+z .
\]

\paragraph{A deterministic cover.}
Buy every single edge, all spines, the same block purchases and the
$p$ tip pairs on gates. By Lemma~\ref{lem:small} only triangles of
three gates ($\mathrm{PPP}$) remain. Each uses three different books.
Take a largest edge-disjoint collection of these triangles subject
to leaving one triangle available in each original object.
If its size is $r$ then $r\le d$. Buy the $3r$ selected edges
and the two gates of one retained page in each touched book.
There are at most $3r$ such books. A missed triangle could be added
without disturbing retained pages in those books. In each untouched
book it uses at most one gate, which we can avoid by choosing the
other page. This contradicts maximality and proves
\[
                     \tau\le3s+a+2c+p+z+9d .
\]

\begin{proof}[Proof of Theorem~\ref{th:lean}]
The following multipliers put all four main coefficients at the
same value after we use the donor bounds.
\begin{center}
\small
\begin{tabular}{@{}llr@{}}
\toprule
Cover & Upper bound on $\tau$ & Weight\\
\midrule
Movable & $5s/2+3a+3c-m/2$ & 131184\\
Fixed   & $5s/2+3a+3c-L/16384$ & 16384\\
Smaller & $5s/2+L/2+3a+2c+z$ & 8199\\
Deterministic & $3s+a+2c+p+z+9d$ & 65586\\
\bottomrule
\end{tabular}
\end{center}
The sum of weights is $221353$. Replace $(8197/2)L$ by
$(8197/2)s$. By \eqref{eq:donors},
\[
 65586p+73785z-65592m
 =16398(p+z-4m)+57387(p+z)-8199p
 \le57387a-8199p .
\]
Thus $221353\tau+8199p\le590274(s+a+c+d)$.
Since $8\cdot221353-3\cdot590274=2$, strictness follows for $\nu>0$.
\end{proof}

The fixed cut has a specific purpose. With $s=L=2$, $c=1$ and
all other counts zero, the movable, smaller and deterministic prices
are all eight for a packing budget of three. The fixed price is
strictly smaller. This numerical example concerns the inequalities
alone.

\section{Simultaneous releases at block weight five}\label{sec:release}

We now start the proof of Theorem~\ref{th:direct} with a new family.
The score change makes a block release as expensive as a book
shrink. We resolve the resulting ties by giving priority to fewer
blocks. The benefit is that we can use several edges of the same
donor in comparing covers.

Among edge-disjoint families maximize $3s+4a+5c$, then minimize $c$,
then minimize $s+a+c$. Retain the edge notation of
Section~\ref{sec:tiles}. Again
\[
                \nu=s+a+c+d,\qquad d\ge0
\]
by taking one triangle per object. The counts of marked spines and
the classification of singles will be new.

Releasing a gate costs one score point by keeping the other page. Releasing one
$\mathrm{K}$ costs one by keeping the book left in the block. Releasing adjacent
$\mathrm{K}$ edges in one block costs two by keeping the face away from their
common vertex. Two gates of the same book in a triangle require its spine or its
tip pair. A red tip pair would upgrade the book to a block. Two edges of the same
block force an internal face.

For each \emph{distinct} $\mathrm{P}$ edge serving as a tip pair, choose one book
using it as recipient. Call this gate a gift and its book the donor. Each donated
gate is the tip pair of just one chosen recipient, even if other books use the
same pair. No page supplies two gifts, since shrinking the donor would upgrade
two recipients. Mark one gift per donor with gifts. Call the marked recipient
spines $U$. With $\ell$ gifts and $k$ marked gifts,
\[
                     \ell\le a,\qquad \ell\le2k .
\]
A recipient of $xy$ can release its spine $uv$ by taking the gift and rotating to
$xy[u,v]$. Its spine ends are outside the donor, since every other donor vertex
has a donor edge to $x$ or $y$. Write $F$ for $\mathrm{P}$ or $U$. We call
$\mathrm{P}$ real and $U$ virtual in an $F$ request. The associated gate of an
$F$ edge is itself for $\mathrm{P}$ and the marked gift for $U$. Its associated
book is the book of the associated gate.

\paragraph{Block purchases.}

For a block, let $L$ consist of its edges used as tip pairs. Choose a recipient
for each as above, calling its spine $V$. Its two ends are outside that block.
The $U$ and $V$ markings are disjoint. Let $j=|L|$, $o$ count the block's
opposite pairs contained in $L$, and $m_0$ be the maximum intersection size of
$L$ with an opposite pair. Put $z=j-m_0$, $Z=\sum z$, $X=\sum(2j-o)$. No three
edges of $L$ meet at a vertex, since releasing the star for two upgrades three
books. Thus $j\le4$. If $o=0$ then $j\le3$ and $z=\max(0,j-1)$. Otherwise $m_0=2$
and $j+o\le6$. In either case
\[
                             X\ge3Z .
\]
Buying a maximizing opposite pair and the rest of $L$ costs $2+z$ and covers
every internal face. Call these the block purchases.

\subsection{Which red triangles remain?}

Ignore triangles containing $\mathrm{B}$ outside $U$ and $V$ for now.
$\mathrm{RRR}$, $\mathrm{FRR}$, $\mathrm{KRR}$, $\mathrm{FFR}$, $\mathrm{KFR}$
and $\mathrm{KKR}$ would insert a single after at most two one-point releases. In
checking this, repeated $\mathrm{P}$ from one book is excluded by the tip-pair
observation. An incident $\mathrm{P}$ cannot be a gate of the donor of $U$, and a
$\mathrm{P}$ in the recipient itself together with $U$ forces the other gate.
Incident $U$ edges have distinct donors and neither recipient is the other's
donor. $\mathrm{SRR}$ would extend a single. $\mathrm{SKR}$ extends one after a
release, a tie lowering $c$.

$\mathrm{VRR}$, $\mathrm{VFR}$, $\mathrm{VKR}$ and $\mathrm{SVR}$ are excluded in
the same way as $\mathrm{KRR}$, $\mathrm{KFR}$, $\mathrm{KKR}$ and
$\mathrm{SKR}$. Indeed a $\mathrm{K}$ meeting $V$ cannot be in its donor, and a
$U$ donor cannot be the recipient of a $V$ it meets. Two $V$ edges can be
released for two unless their gifts are opposite in one block. Charge this
exception to the pair. The two spines occur together in at most one triangle, so
over the entire proof of any one cover there is at most one exception per
opposite pair.

The remaining red triangles, apart from those $\mathrm{VVR}$ exceptions, are
$\mathrm{SSR}$ and $\mathrm{SFR}$. Call them contacts on their $\mathrm{S}$
demands, as before. A contact with a gate or a $U$ edge will be called an $F$
contact. At a specified demand it is also called a witness. The tip on a demand
is the vertex off that edge. An $\mathrm{SSR}$ has two different owners. At an
owner contacts on distinct demands can intersect only on the same red edge.
Indeed a shared tip would otherwise have two reds to that owner. Thus contacts on
a demand correspond to distinct reds, each red occurring on at most two demands
of one owner.

\subsection{Paying for several releases at once}

\begin{lemma}[Simultaneous release]\label{lem:release}
Suppose each of several edge-disjoint triangles to be inserted meets
the union of the old book supports exactly in its one requested $F$
edge. Account separately for changes to singles and blocks.
For $g$ requests the net book cost is at most $2g$, allowing an
inserted triangle to become a book. It is at most $2g-1$ if
$1\le g\le3$ and no $U$ is requested together with its gift.
\end{lemma}
\begin{proof}
To see this, give each request two points. A double means a request for both $U$
and its gift. A normal $U$ sends one to its donor with a virtual gate request.
When the gift is itself required by a real request, mark that real gate doubled,
send no virtual request and transfer one point from the doubled gate to the
stranded $U$. In a book each ordinary real gate now brings two, each virtual or
doubled gate one, and an unrequested, normal or stranded spine brings zero, one
or three respectively. Local gate requests are distinct, at most one virtual or
doubled.

\begin{itemize}\setlength{\itemsep}{2pt}
\item Without a spine request keep the book, shrink it or drop it according as zero,
one or two pages are hit. The only possible shortfall is two hits on opposite
pages bringing three. In that case one is real. Extend its new triangle by the
old page on the requested gate, using the free mate and spine for a refund of
one. The same refund is available for two ordinary hits on opposite pages.
\item For a normal $U$ take the gift. With no local gates rotate for free. With one
keep the triangle through the gift and the spine end away from that gate for a
cost of one. With at least two drop the book, costing four at most.
\item Drop a stranded book. With no gate request extend the inserted triangle through
the spine by either page, refunding one. Otherwise the available points reach
four.
\end{itemize}

The refunds use different triangles since each requires one $F$ edge, and the old
edges used by a refund are available within its book. An unused released gift can
be discarded. For strictness without doubles, a normal spine without slack needs
both a virtual and a real local gate. If every normal spine did so, each would
receive a virtual request from another one, requiring at least two spines and two
real requests. Without $U$ the real-only accounts have slack for every nonempty
book using the refund. This proves the assertion.
\end{proof}

\paragraph{Contacts at one owner.}

An $\mathrm{SSR}$ joining two removed owners earns three. A lone hit on a
surviving owner attaches as a new page for one. For $i\ge2$ disjoint hits there
replace the owner by those triangles for $3i-3>i$. An $F$ contact earns at least
one on average by the release argument. Thus no owner has three disjoint contacts
on its three demands. Removing it would recover at least three, strictly if any
$F$ occurs, since a $U$ and its gift cannot both touch a single (all four
connecting edges are gates). Equality with ordinary attachments reduces the
number of objects.

By the row and column argument of Lemma~\ref{lem:centers}, if all three lists are
nonempty their red union has size at most two or two lists are singletons with
the same red. In the first case there are at most four contacts.

\subsection{Two-contact tests}

Two disjoint $F$ contacts on different demands of an owner must have associated
gates on opposite pages of the same book. They cannot have identical associations
since a single cannot meet both a spine and its gift. Otherwise remove the owner
and insert both for a strict gain after at most two one-point releases. The same
gain applies with two owners, a joining $\mathrm{SSR}$ and two disjoint $F$
contacts on the remaining demands avoiding the join, provided a $U$ and its gift
are not requested together. In this second use a coincident associated gate must
be allowed as an additional obstruction. For different books, if a recipient also
supplies one required gate, keep a triangle on the gift avoiding that gate, at
the same cost as the shrink. This works also for a chain of two rotations. Two
different gates on the same page need just one shrink.

A demand has at most two $F$ contacts with a specified associated book. A real
contact uses a gate at a demand endpoint in that book. With both endpoints
present they are the tips, and no gate gives a contact. With one endpoint present
it supplies at most two gates. A $U$ contact avoids its donor on the whole
demand. Indeed one demand end is on $U$ and the other has a red edge to the
opposite $U$ end. That other demand end cannot be a gift tip, and each remaining
donor vertex has a donor gate to a gift tip, giving $\mathrm{PPR}$ with the red.
When neither endpoint is in the book only its single $U$ can contribute.

\subsection{A seven-vertex exchange}

\begin{lemma}[Seven-vertex exchange]\label{lem:seven}
A contact using $U$ cannot be disjoint from an $F$ contact on another
demand of the same owner.
\end{lemma}
\begin{proof}
The second must be real on the opposite page of the donor. Label the single
$012$, the $U$ contact $023$, and the other $124$, which uses the real gate $14$
since the donor misses $0,2$. The tips $3,4$ are distinct by the intersection
rule. The gift misses $1$, since either possible $U$ end on the single sees $1$
by $\mathrm{S}$. It misses $4$ as well. For $U$ $23$ this follows from red $24$,
and for $U$ $03$ it follows from $\mathrm{PRR}$ on $234$ with reds $23,24$. The
gift also avoids $3$ since that is an end of the recipient spine. Thus label the
gift $56$, with $5$ its spine end. The donor is $15[4,6]$ or $45[1,6]$ and the
recipient is the $U$ spine with tips $5,6$.

Drop the single and both books for eleven. Each row inserts three singles and a
book for thirteen using only their edges and the two reds.

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
U & Donor & Singles & Book\\
\midrule
$03$ & $15[4,6]$ & $023,124,356$ & $01[5,6]$\\
$03$ & $45[1,6]$ & $015,023,124$ & $56[3,4]$\\
$23$ & $15[4,6]$ & $023,126,356$ & $45[1,2]$\\
$23$ & $45[1,6]$ & $145,246,356$ & $02[1,3]$\\
\bottomrule
\end{tabular}
\end{center}

The four rows distinguish both possible positions of $U$ and both
possible donor spines. Each new book omits its tip pair, so none
uses an edge of a surviving object.
\end{proof}
Figure~\ref{fig:exchange} shows the first row. The exclusion concerns
one owner. Across a join we must still allow movable spines.

\section{When two singles need the same book}\label{sec:options}

Two covers will compete for the same savings. In one we want to
omit crossing demands. In another we must pay for triangles on
uncontacted edges. We first show that when the omissions conflict,
the latter triangles can often be hit with a common purchase.

A rich single has precisely two nonempty contact lists, both of size at least
two. Its other edge is its blank. Call sizes $(2,2)$ medium, sizes
$(2,\ge3)$ short, and sizes $(\ge3,\ge3)$ large. Let $h$ count large owners. These names refer to the
original markings. With at least three $F$ contacts on one demand a large single
is concentrated. All other large singles are regular. Each contacted regular
demand has at least one $\mathrm{SSR}$. Singles that are not rich are called
light.

An $\mathrm{SSR}$ is a \emph{join} of its two demands. Owners linked by a join
are adjacent. Two owners with two joins must use different demands on each side.
Otherwise write the repeated demand as $oa$ and the other two as $oc,od$. The
reds $ac,ad$ give $\mathrm{SRR}$ on $cd$. Thus the joins use different reds and
are edge-disjoint. Two joins already pay for removing both owners.

An \emph{option} is a triangle on a regular blank and two $\mathrm{P}$ gates. Its
\emph{support} consists of the books of the gates. The other gate on
the page of a gate is its \emph{mate}. A regular owner with an option is
active. After removing its owner an option returns one point, either by shrinking
two books and inserting the triangle, or, in the one-book case, by upgrading that
book using the blank. The latter case always supplies the two triangles over the
tip pair.

\subsection{Concentration}

\begin{lemma}[Concentration]\label{lem:concentration}
If a demand has three $F$ contacts, the other demands are $F$-free.
The $F$-free contacted demands of concentrated owners are pairwise
unjoined.
\end{lemma}
\begin{proof}
Fix three $F$ contacts on $ab$ of $abc$. There is no $F$ contact on $bc$.
Otherwise the latter has different red from at least two of the three. Their
associated gates must be on the page opposite its own associated gate by
Section~\ref{sec:release}. The two are real at one tip of that book, since two
gates incident with a spine end are on \emph{different} pages. Write $i,j$ for
the book spine ends. The common tip cannot be $b$. If it were, $bc$ could neither
avoid the book for $U$ nor use an opposite-page gate at $b$ or at $c$ (the latter
would require $c$ to be the other tip, making $b,c$ the two tips and leaving no
red edge on $bc$ in that book). Thus $a$ is the tip and $bi,bj$ are red. A real opposite-page contact requires $c$ to be the
other tip and then uses one of those very reds, contrary to the choice of two. A
virtual contact is excluded directly by Lemma~\ref{lem:seven}.

Select the $F$-free demand of every concentrated owner. No two can be joined by
an $\mathrm{SSR}$. Suppose otherwise, fixing three witnesses on each opposite
demand. If the two opposite demands meet, they meet at the unique common vertex
of the owners. No witness loses its red to the joining triangle. Each meets at
most one witness across, through an identical tip. Unless there is a disjoint
pair with different associated books, every witness faces at least two contacts
with its own book. There are at least two distinct books on the first side,
impossible with three choices on the second.

Otherwise write the join as $oac$ on owners $oab,ocd$. If one opposite demand
meets $o$ and the other does not, say $ob$ and $cd$ (symmetrically $ab$ and
$od$), then on $ob$ no witness can use red $ac$ or have tip $c$ or $d$ (as
$oc,od\in\mathrm S$), so all three witnesses on $ob$ survive with tips outside
$\{o,a,b,c,d\}$. On $cd$ at most one witness ($acd$) is lost to red $ac$, leaving
at least two survivors, and every survivor pair across $ob,cd$ is edge-disjoint
and avoids $oac$, forcing all three witnesses on $ob$ to share one survivor's
associated book, impossible by Section~\ref{sec:release}. It remains that the
opposite demands are $ab,cd$. The only possible losses have tips $c,a$
respectively and red $ac$. A surviving choice with tip outside the opposite
demand meets no choice there. Such a choice exists on each side, even after a
loss, since that loss already used one of the two possible internal tips. If
either side still has three choices, take such an outside choice on the other
side and avoid its book. If both lost a choice, $bc,ad$ are $F$. Unless we are
done, the two outside choices force all survivors to have the same associated
book. The two on each side are real. The outside choice across forces both gates
on a side to lie on one page, hence to meet at a book tip. Thus the two demands
each have a book tip and an endpoint red to both spine ends. The latter two
endpoints cannot be $a,c$ ($\mathrm{RRR}$), $a,d$ or $b,c$ ($\mathrm{FRR}$). If
they are $b,d$ the tips are $a,c$, impossible since $ac$ is red. Each disjoint
pair with different books contradicts the two-contact test, since
the join and both witnesses could then replace the two owners for
a gain of at least $9-6-2=1$.
\end{proof}

\subsection{Which gates can an option use?}\label{sec:which}

The first paragraph of the proof of Lemma~\ref{lem:concentration} proves that \emph{an $F$
contact cannot have different red from two $F$ contacts across the owner}. Apply
the two-opposite-gate argument there to just those two. Thus a $(2,1)$ split of
$F$ counts has a repeated red, and $(2,2)$ has two. Another consequence for a
list opposite a list of length at least three is that two real $F$ witnesses on
one page are impossible. On the opposite demand take a contact avoiding both
reds. It must be an $\mathrm{SSR}$ by the preceding observation. Shrink once,
insert the two witnesses as a book, attach the $\mathrm{SSR}$, and gain
$4+1-3-1=1$.

Every $F$ contact of a regular owner has a disjoint $\mathrm{SSR}$ across. Indeed
if only one $\mathrm{SSR}$ is there, there are two $F$ contacts there, one
already using the prescribed $F$ contact's red. Thus even this last
$\mathrm{SSR}$ survives.

For every option at such an owner, the option must use the associated gate of any
of its $F$ contacts or a gate on the opposite page of that book. Call these three
gates the allowed set. Otherwise insert the $F$ contact, its disjoint
$\mathrm{SSR}$ and the option after removing the owner. An option avoiding the
book returns one point, the $F$ contact two and the $\mathrm{SSR}$ at least one.
A mate of the associated gate needs no further shrink, which only helps. A $U$
request can use the same recipient that must shrink for the option. Keep the
triangle on the gift away from the requested option gate. Such a recipient cannot
be upgraded by the blank since its tip pair is already $\mathrm{P}$. An upgrade
of the associated book itself already meets the allowed set. These checks apply
also to the next exchanges.

\emph{Two $F$ contacts force the opposite list to be $F$-free when the longer of the
two lists has size at least three.} Otherwise the $(1,2)$ or $(2,2)$ $F$ counts
above give a different-red cross pair with at least one of its reds repeated. Use
the seven-vertex exchange to see that both are real. At a single $abx$ with these
demands on $ax,bx$, one of the two gates must use a terminal $a$ or $b$ because a
repeated red is incident to $x$. The other cannot use $x$. Otherwise $x$ and that terminal
would be two vertices in the book joined by an edge of the single.
They would have to be its two tips, precluding a contact on that
demand in the book. Thus $a,b$ are the two tips. The two
opposite-page gates must run to different spine ends since their reds differ. The
two repetitions are forced by the gates from both tips to both spine ends. In
particular, on the shorter list two real gates on one page face a list of size at
least three, already excluded above. This statement concerns two different
nonempty lists at one owner.

\subsection{Transferring a restriction across a join}

\begin{lemma}[Allowed gates across a join]\label{lem:allowed}
Suppose a join links one owner to an active owner. An $F$ contact
on another demand of the first owner disjoint from the join forces
every option of the second to use a gate in its allowed set.
\end{lemma}
\begin{proof}
Write the join as $oac$ on $oab,ocd$, with $oa,oc$ single edges and $ac$ red. Fix
the witness on the first side and an option on the second.

An additional disjoint join pays three more, allowing the option for a strict
gain. Dispose of that case first. On the second owner's remaining contacted
demand, a contact meeting the join can only be $acd$ on $cd$ with red $ac$.
Indeed $od$ cannot use $ac$, and using $oa$ on $od$ would require red $ad$,
giving $\mathrm{SRR}$. Using $oa$ on $cd$ is impossible. On $cd$ the contact at
$o$ would be the single itself.

If there is a surviving $\mathrm{SSR}$ disjoint also from the witness, use the
join, witness, $\mathrm{SSR}$ and option. Unless the allowed-set rule holds this
recovers at least seven for six. An $\mathrm{SSR}$ can meet the prescribed $F$
only in its red or $\mathrm{S}$ edge. The $\mathrm{S}$ case is a second join. If
an $\mathrm{SSR}$ was lost to the join then $ad$ is $\mathrm{S}$ and the fixed
$F$ cannot have tip $c$ or $d$ on $ob$ or $ab$, since $oc,od,ad$ are $\mathrm{S}$
and $ac$ belongs to the join. It therefore meets none of the remaining choices on
$cd$. If no $\mathrm{SSR}$ was lost to the join, at most one can be lost through
the witness red.

Consequently the only case still needing proof has a unique $\mathrm{SSR}$ and
exactly two $F$ choices on the remaining demand. If the $\mathrm{SSR}$ was lost
through the witness red, a further loss to the join could in principle be an $F$
triangle $acd$ with red $ac$ and $ad$ $F$. But a fixed $F$ on $ob$ cannot have
tip $c,d$, and on $ab$ a tip $d$ would use $ad$ $F$ and red $bd$. An
$\mathrm{SSR}$ sharing that red on $cd$ would require $bc$ $\mathrm{S}$. Here
$ad$ itself is the $F$ edge of both $acd$ and the fixed witness, so the same-owner
rule gives the claim immediately. More generally any common $F$ edge settles the
claim this way. In all remaining cases both $F$ choices survive. Each must have
association identical to the witness gate or on its opposite page, by the
two-owner test. This includes a double, whose two associated gates are identical.
They therefore belong to one associated book, are real, and cannot be mates by
the argument in Section~\ref{sec:which} excluding two witnesses on one page. They are on opposite pages, so one is the
witness's associated gate itself. The same-owner rule for that choice proves the
claim.
\end{proof}

\begin{lemma}[Intersecting supports]\label{lem:support}
Every option of an active owner shares a supporting book with every
option of an adjacent active owner.
\end{lemma}
\begin{proof}
Again write the join as $oac$ on $oab,ocd$. If the supports were disjoint,
choose a contact on the first remaining list
avoiding the join. It cannot use the second remaining demand by the second-join
case. Neither blank has a contact. On the other list it destroys at most
two choices, since an edge intersection off the demand uses a tip among at most
two vertices of this contact (if it misses both demand ends there is no
intersection). If the join itself destroyed one choice, this was $acd$ on $cd$. A
chosen contact on $ob$ avoiding the join cannot use $c$, and if it uses $d$ it
uses $od$ $\mathrm{S}$ and must have $bd$ red. Its possible tips of intersection
on $cd$ are $o,b$, the former impossible. On $ab$ it cannot use $c$ and when it
uses $d$ the tip $a$ is already lost. Thus at most one further loss occurs. There
is always a disjoint choice. On each side using an $\mathrm{SSR}$ realize the
option too, earning two, and on a side using an $F$ contact skip the option,
earning two. The same-owner rule puts each $F$ association within its own support.
Disjoint supports keep these releases compatible by Section~\ref{sec:release} and
the recipient check above. The return with the join exceeds six.
\end{proof}

\subsection{Covering the neighbors of a concentrated single}

Select the $F$-free demand of every concentrated owner. Each such selection can
pay for \emph{all} options at its adjacent active owners using at most three
edges, in addition to gifts already budgeted. Here and below adjacency to a
selection means a join using the selected demand.

Fix three $F$ witnesses on the other demand. Each can lose at most one join,
through its red. Each join avoids at least two witnesses. If their three
associated books are distinct, every join must lose one since an option uses at
most two books. Buy the at most three neighboring blanks.

Otherwise two witnesses use one associated book. They must both be real by
Section~\ref{sec:release}. They cannot be on the same page. Shrink that book,
replace the owner by the two contacts as a book on their common demand and attach
an $\mathrm{SSR}$ on the $F$-free demand avoiding both reds. At least three
choices were available, so this gains $4+1-3-1=1$. Thus the gates are on opposite
pages, incident to the same spine end. Every option of a neighbor at a join
avoiding both must use this book. No option can use two gates of it, since its
blank would be the tip pair $uv\in S$ and form $\mathrm{SRR}$ with the two
witness reds to $u,v$. Thus the option uses only one gate there, which lies in
both allowed sets of Lemma~\ref{lem:allowed} and is therefore one of the two witness
gates. With no lost join across the two witnesses, buy both gates. For one lost
join, label the owner $abx$, selected demand $bx$, witnesses $axu,axv$ with gates
$au,av$, book $aj[u,v]$ and reds $xu,xv$, with $xu$ used at the lost join; then
$bu$ is $\mathrm{S}$, and no further neighboring active owner can use $au$ (it
cannot contain $a$, and including $u$ requires $xu$ or $bu$, the latter giving
the same join since the demand is fixed), so buying the exceptional blank and
$av$ suffices.

If both joins are lost, label the owner $abx$, selected demand $bx$, witnesses
$axu,axv$ with gates $au,av$, book $aj[u,v]$ and reds $xu,xv$. This orientation
is forced since the lost reds touch $bx$. Both $bu,bv$ are $\mathrm{S}$. Buy the
blanks of those two neighbors. In fact there is no further adjacent active owner.
For instance a further option using $au$ would have either $a$ or $u$ on its
blank. The former cannot be in a neighboring owner, which already meets $abx$ at
$b$ or $x$. The latter would require that owner to contain $xu$ or $bu$, also
impossible. The same applies at $v$. Thus in all cases two payments suffice for
a repeated association.

\subsection{The effect of separation}\label{sec:sep}

In a separated graph a collision on two demands of a single makes a four-clique
on that single and the outside tip. Thus there is at most one repeated red.
Neither $U$ nor any edge already in a different four-clique can participate in
the collision.

\begin{lemma}[Separated collisions]\label{lem:collision}
If two $F$ contacts on distinct demands share a red in a separated
graph, neither demand admits a further $F$ contact.
\end{lemma}
\begin{proof}
Suppose $ax,bx$ of a single $abx$ carry $F$ contacts with common red $xi$. Then
neither demand has any other $F$ contact. Indeed $ai,bi$ are real gates. Consider
the book of $ai$. It cannot contain $x$ because $ax,ix$ are both outside the
book. If it contains $b$, then $a,b$ must be its tips and $i$ one spine end. Its
other spine end gives a second four-clique containing $abi$, impossible. Thus a
different $F$ contact on $bx$, which by Section~\ref{sec:release} must have
association on the opposite page of this book, cannot be real.

A virtual contact would be disjoint from the contact on $ax$, contrary to
Lemma~\ref{lem:seven}. Interchange $a,b$ for the other demand. Consequently a
demand with two $F$ contacts forces all other demands of its owner to be $F$-free
under separation, since otherwise the concentration argument first forces a
collision.
\end{proof}

In the three-purchase proof three distinct associations need at most one
exceptional blank since only one red can repeat (while a repeated association
already needs at most two payments by the general argument in
Section~\ref{sec:options}).

\paragraph{Counting option payments.}

In both settings pay for all gifts separately in the deterministic cover. Count a
regular owner as active whenever it has any option, even if a gift already pays
for it. Reuse $p$ for a new count, namely the concentrated owners plus the
additional purchases to cover the regular options. Buying individual blanks
always gives $p\le h$. We will use a saving of one for each of the $h-p$ omitted
purchases in the deterministic cover.

We can first set aside any regular owner all of whose options contain gifts. It
needs neither a further purchase nor a withdrawal. In the retirement counts
below, only active owners still needing payment are present.

\section{Four prices and a triangle-free graph}\label{sec:prices}

In the rest of this proof $C$ denotes a full cut, $E$ and $G$ two
cuts with fixed block purchases, and $D$ a deterministic cover.
In subscripts and prices $G$ will refer to this cut. We use
$C_s,E_s,G_s,D_s$ for charges to singles, including repairs and the
option payments just defined. The following are the target bounds,
with $\rho=8$ in general and $\rho=7$ in the absence of a five-clique
(in particular for every separated graph, since a five-clique contains
distinct four-cliques sharing a triangle).
\begin{equation}\label{eq:four}
\begin{aligned}
\tau&\le C_s+3a+3c-k/2-X/4-\sigma,\\
\tau&\le E_s+3a+2c+Z-k/2-X/4,\\
\tau&\le G_s+3a+2c+Z-\ell/2-X/4,\\
\tau&\le D_s+a+2c+Z+\ell+\rho d .
\end{aligned}
\end{equation}
Here $\sigma\ge0$ is an optional spine saving. Each cut uses fair
independent vertex colors. The full cut is expensive on blocks, the
block cuts are expensive on singles and the deterministic cover is
cheap on books. Normalize the weight of $C$ to one.

\begin{center}
\small
\begin{tabular}{@{}lccccc@{}}
\toprule
Setting & $e$ for $E$ & $g$ for $G$ & $w$ for $D$ & $J$ & $L_0=J-1/8$\\
\midrule
general & $9/80$ & $53/160$ & $71/160$ & $53/320$ & $13/320$\\
separated & $2/29$ & $23/58$ & $27/58$ & $23/116$ & $17/232$\\
\bottomrule
\end{tabular}
\end{center}

Here $e+g=w=(1-e)/2$ and $J=g/2$. We show
\begin{equation}\label{eq:single}
 C_s+eE_s+gG_s+wD_s\le(2+e+6w)s.
\end{equation}
Start with three per single in $E,G,D$ and two in $C$. Thus a single can spend
$e$ above two in $C$, plus its weighted savings from the other prices. In
particular, a large owner with two promises starts at $5/2$ in $C$ and saves
$1/2$ in both block cuts. It needs $J$ more, allowing $w(h-p)$ toward this bill
collectively. A short owner starting at $19/8$ with those same openings needs
$J-1/8$. All credits are lower bounds. We charge duplicate instructions
separately unless we explicitly combine them.

\paragraph{How the prices fit together.}
It helps to follow one large regular owner. Its blank costs one in
each block cut if bought outright. Opening it whenever it crosses
saves $1/2$ in each, worth $(e+g)/2=w/2$ in the sum. This leaves
$1/2-e-w/2=J$ to recover. If the blank can be omitted in $D$ as
well, that alone saves $w>J$. Otherwise we offer the two contacted
edges for withdrawal in $C$. A join prevents both ends from being
withdrawn. When these conflicts are numerous, the common purchases
of Section~\ref{sec:options} let us return to $D$ and save on
several blanks at once. This is why the degree in the next graph
determines which cover supplies the saving.

\subsection{Independent sets of crossing demands}

Join $\mathrm{S}$ demands when they form an $\mathrm{SSR}$. This simple graph is
triangle-free. Three pairwise incident edges in the original graph either form a
triangle, incompatible with red third edges, or a star, in which case the three
outer vertices give $\mathrm{RRR}$. Adding pendant vertices preserves this fact.

\begin{lemma}[Shearer \cite{shearer}]\label{lem:shearer}
In a triangle-free graph with degrees $d_v$ there is an independent
set of size at least $\sum_v f_{d_v}$, where $f_0=1$ and
$f_i=(1+i(i-1)f_{i-1})/(1+i^2)$ for $i\ge1$.
\end{lemma}
\begin{proof}
Put $\Delta_i=f_{i-1}-f_i$. Induction gives $f_i\ge3/(2i+4)$, with numerator
difference $(2i-1)(i-1)$ after substitution. Hence $\Delta_i>0$ by the
recurrence. Also
\[
 (1+i)f_i=1+i(i-1)\Delta_i,\qquad
 (i^2+2i+2)\Delta_{i+1}=f_i+i(i-1)\Delta_i .
\]
The lower bound implies $(2i^2+6i+2)f_i\ge3i+2$ for $i\ge1$, hence
$f_i\le(3i+2)\Delta_i$ and $\Delta_{i+1}\le\Delta_i$.

Delete each possible closed neighborhood in turn and add its center to an
independent set of the remainder. In the sum over centers the removed potential
is $\sum_v(1+d_v)f_{d_v}$. A vertex $u$ outside the deleted neighborhood gains at
least $\Delta_{d_u}$ per lost neighbor. Every path of length two from $u$ ends
outside its own starting vertex's closed neighborhood, so total gains are at
least $\sum_u\sum_{v\sim u}(d_v-1)\Delta_{d_u}$. This dominates $\sum_u
d_u(d_u-1)\Delta_{d_u}$ by grouping the two directions of each edge and using
decreasing differences. Thus the sum of net losses is at most the order. Some
center costs at most one, proving the claim by induction from the empty graph.
\end{proof}

A \emph{promise} buys a demand even when it crosses. Offer some promises for
withdrawal, keeping as candidates only crossing edges for which \emph{all} $F$
contacts have their $F$ edge monochromatic. Withdraw a maximum independent set of
the candidates. A join of two offers is safe, and the other joins will have a
promise or a specific repair. With $i$ $F$ tests and $j$ offered neighbors the
contribution guaranteed in the sum is at least
\[
    2^{-i}P(j),\qquad P(j)=2^{-1-j}\sum_{r=0}^j \binom jr f_r.\tag{4}\label{eq:potential}
\]
Indeed fix the endpoint colors different. Every $F$ test and every
crossing-neighbor test uses a different outside tip. Count even neighbors
subsequently disqualified. We call these neighbors, counted before testing
eligibility, \emph{raw neighbors}. The degree only decreases, which helps. $P$ is
decreasing and discretely convex by coupling successive binomial sums with fresh
bits. We use \eqref{eq:potential} as a sum of contributions, without requiring any individual
vertex to be selected that often.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
\node[panel] at (2.02,3.35) {Two contacts};
\foreach \p/\x/\y in {0/0/1.5,1/4/1.5,2/2/.22,3/0/.22,4/4/.22,5/2.92/2.62,6/1.08/2.62}
  \coordinate (p\p) at (\x,\y);
\draw[gate] (p0)--(p5)--(p3)--(p6)--(p0);
\draw[gate] (p6)--(p1)--(p4)--(p5);
\draw[spine] (p1)--(p5) (p0)--(p3);
\draw[clay,line width=1.45pt] (p5)--(p6);
\draw[rededge] (p3)--(p2)--(p4);
\draw[single] (p0)--(p1)--(p2)--cycle;
\foreach \p/\pos in {0/left,1/right,2/below,3/below,4/below,5/above,6/above}{
 \node[pt] at (p\p) {};\node[\pos,inner sep=3.4pt] at (p\p) {$\p$};}
\end{scope}
\begin{scope}[shift={(5.35,0)}]
\node[panel] at (1.55,3.35) {Competition};
\foreach \p/\x/\y in {a/0/2.4,b/1.55/1.38,c/3.1/2.4,d/3.1/.36,e/0/.36}
  \coordinate (\p) at (\x,\y);
\draw[single] (a)--(b)--(c) (d)--(b)--(e);
\draw[rededge] (a)--(c) (a)--(e) (c)--(d) (e)--(d);
\foreach \p/\pos in {a/above,b/above,c/above,d/below,e/below}{
 \node[pt] at (\p) {};\node[\pos,inner sep=3.8pt] at (\p) {$\p$};}
\end{scope}
\begin{scope}[shift={(9.68,0)}]
\node[panel] at (2.15,3.35) {Suppression};
\foreach \p/\x/\y in {L/.46/2.44,C/2.1/1.36,R/3.74/2.44,D/2.1/.25}
 \coordinate (\p) at (\x,\y);
\draw[ink] (L)--(C)--(R);
\draw[-{Stealth},clay,dashed,line width=1pt] (D)--(2.1,1.09);
\foreach \p in {L,R}{\node[pt] at (\p) {};}
\node[above] at (L) {$be$};\node[above] at (R) {$bc$};
\node[draw=sea,fill=white,rounded corners,inner sep=3pt] at (C) {$bd$};
\node[tag,below] at (D) {sole trigger};
\node[right,tag] at (2.34,.72) {keep $bd$};
\end{scope}
\end{tikzpicture}
\caption{Left, the first exchange row with $U=03$, gift $56$ and
two dashed reds. Middle, four demands at $b$ and four red pairs
produce a four-cycle of joins. Right, a designated repair can force
a crossing demand to stay bought. Its neighbors may still compete
for withdrawal.}
\label{fig:exchange}
\end{figure}

\section{Light singles and choices of openings}\label{sec:light}

We first describe what each cut buys. We can then compare the cost
of repairing a contact in $C$ with the saving from omitting an edge
in $E$ or $G$. Section~\ref{sec:block} proves that the omissions
can be made together.

A full cut buys all monochromatic nonred edges, plus some crossing promises. A
contact triggers when both nonred edges cross. For $q$ contacts sharing an edge,
buying that edge once if any triggers has expectation at most
\[
                    H(q)=(1-2^{-q})/2.
\]
Condition on the common edge crossing if nonred or being monochromatic if red.
Each distinct third vertex supplies one independent test. Repetitions only reduce
the bound. We may keep duplicate instructions across accounts and take their
union.

\paragraph{Two block cuts.}

Two other cuts $E,G$ begin with all $\mathrm{S}$ bought. They buy the block
purchases, all spines except $U$ and $V$, and monochromatic $\mathrm{P}$, $U$ and
$V$. In $G$ additionally make the other chosen recipient spine $U'$ of each
two-gift donor subject only to monochromatic purchase. This changes neither the
original contacts nor their classification. To open an $\mathrm{S}$ edge is to
omit its crossing purchase, with any extra conditions stated below. We prove the
$\mathrm{K}$ and new-red safeguards in Section~\ref{sec:block}.

For a donor supplying two gifts let $U'$ denote the other chosen recipient spine.
Its endpoints and those of its mate $U$ are disjoint. If the gifts meet, a common
spine endpoint would repeat a gate. For disjoint gifts suppose the donor is
$01[2,3]$, the gifts $02,13$ and recipients $45[0,2],46[1,3]$. These labels are
distinct by the donor avoidance property. Replace the three books by singles
$012,034,245$ and book $16[3,4]$, increasing twelve to thirteen.

A \emph{guard} for opening an edge $e$ with a specified indispensable $U$ contact
requires the paired $U'$ monochromatic, only in $G$, only if it exists and meets
$e$ at a vertex. For any one owner there is at most one contact using a fixed
$U$. Otherwise the common $U$ edge would have to run from a common demand vertex
to a tip red to the other two vertices, giving $\mathrm{SRR}$.

\subsection{Promises in the full cut}

In each full cut buy all $\mathrm{B}$ except $U$ and $V$, plus monochromatic
$\mathrm{S}$, $F$, $\mathrm{K}$ and $V$. Repair a possible $\mathrm{VVR}$ by
paying its red if both spines cross. This costs at most $1/4$ per opposite pair.
Before charging for $\mathrm{S}$, the price is $3(a+c)-k/2-X/4$, since each $V$
saves half, with at most the stated quarter added back. A simultaneous optional
saving is available. For every other spine, meaning $\mathrm{B}$ outside $U$ and
$V$, withdraw its crossing purchase unless a triangle on it containing red has
all its nonred edges crossing. A spine with two reds in one triangle gets zero
saving. Otherwise with $m_b$ red triangles on it the saving is $2^{-1-m_b}$ by
distinct third vertices, including when another spine supplies a test. All red
triangles involving these spines are hit, as are red-free triangles by
monochromatic purchases. Denote the sum by $\sigma$. We retain this nonnegative saving in the final inequalities.

Monochromatic $\mathrm{S}$ costs $3/2$ per single. A promise adds $1/2$.
Repairing a list means buying the demand when any contact triggers. Medium owners
repair both lists for $9/4$, short owners promise the long demand and repair the
short for $19/8$, and large owners promise both. To \emph{designate} a contact is
to ask its other owner to help pay for the repair. We settle these requests in
Section~\ref{sec:offers}. A contact with two repair instructions can keep just
one, as long as it is executed whenever needed.

For light singles with no contacts buy just the monochromatic edges. With one
contacted demand promise it. The price is then at most two.

With two singleton lists repair both. With lists $(1,2)$ repair by demand, and
with three singleton lists repair by red. Each of the last two prices is at most
$17/8$. Request $1/8-e$ by designating one $\mathrm{SSR}$ for the rule in
Section~\ref{sec:offers}, choosing a singleton group first if possible. In
separation, if the two-contact demand has two $\mathrm{SSR}$ contacts and the
singleton has no $\mathrm{SSR}$, use the two-$\mathrm{SSR}$ rule of
Section~\ref{sec:offers} instead. Its provisional promise, when used, replaces
the two-contact repair. This requires $1/4-e\le J$ and has degree at most two. We
may use the same treatment for any such two-$\mathrm{SSR}$ demand in this light
case.

Here are the exceptions to designation. In three singleton lists there is a
repeated red, say $xi$ on $ax,bx$. If all are $F$, the contact on $ab$ compares
disjointly with both. The two associated gates for $ai,bi$ must lie on one page.
They cannot both be $U$. If one is $U$ its donor would contain the other gate
incident to its endpoint $i$, impossible. Two reals on one page force the
$\mathrm{S}$ edge $ab$ to be a spine. In $(1,2)$ all $F$ is impossible under
separation by Lemma~\ref{lem:collision}. In general it forces a common red by
Section~\ref{sec:options}. When the singleton and its partner on the other list
trigger and the third contact does not, replace two payments by that red. This
event has probability $1/16$ or more. The two triggers impose three binary
relations on four vertices and the remaining tip is fresh. This suffices.

The remaining light lists have the following three forms. We call
a group of contacts submitted for payment at a red an \emph{entry}.
In each description the busy demand is the one with the longest list.

\begin{itemize}\setlength{\itemsep}{2pt}
\item \emph{Long.} Sizes $(1,n)$, $n\ge3$. Promise the busy demand. Enter the singleton
at its red, proposing to open the blank.
\item \emph{Shared.} Sizes $(1,1,n)$, $n\ge2$, singleton reds equal. Enter both
singleton contacts together at that red. Promise the busy demand for $n\ge3$,
otherwise repair its two contacts. Propose opening both singletons. No busy
contact uses the shared red.
\item \emph{Distinct.} The remaining case has sizes $(1,1,2)$ with two different
singleton reds, both repeated on the busy list. Write $abx$ with busy $ab$ and
reds $ai,bj$ on $ax,bx$. Enter the two contacts on each red as one entry. Each
entry proposes opening the opposite singleton. This case requires two
four-cliques sharing the owner, impossible under separation.
\end{itemize}

For a triangle on singleton $ax$ with red $xv$ and partner $av$, its oriented key
is $(av,a)$. The key for a proposal is that of the singleton \emph{remaining}
after opening (for a long entry, its only singleton). The key is needed only for
long and distinct entries in the light accounts.

\subsection{Which proposals may be used together?}

Use at most one proposal per red, with the two singleton openings of a shared
entry counted as one proposal. A distinct owner may make proposals only when both
its reds are reserved to it, including when just one proposal is used.
Section~\ref{sec:block} proves that only certain keys need capacity one.

\smallskip

\begin{itemize}\setlength{\itemsep}{2pt}
\item A long proposal opens the crossing blank in $E$. Use the guard and new-contact
tests of Section~\ref{sec:block} in $G$. Call the key restricted if its partner
is $\mathrm{S}$ and the key terminal lies on the blank. For such a key neither
test occurs. Indeed the singleton red misses the blank and cannot repeat on it.
For an unrestricted long proposal we have savings $1/2$ and at least $1/4$,
except with two tests. In the latter case use $1/8$ in $G$ and request the
general representative credit of Section~\ref{sec:offers}.
\item A distinct proposal to open $ax$ requires $ax,ai$ crossing. Its indispensable
contacts are $bxj,abi$. At most one uses $U$, since if both did they would be
disjoint contacts with different donors. Apply its guard in $G$. The savings are
$1/4$ and at least $1/8$, since the paired spine has a fresh endpoint outside
$axi$ (if incident at $x$ it cannot use $i$ when $xi$ is an existing $\mathrm{S}$
or $F$ edge). Call the key restricted only if \emph{both} indispensable partners
are $\mathrm{S}$. Then there is no guard.
\item Use at most one restricted proposal per oriented key. At a key of restricted
distinct proposals without a matched long, choose any successful one separately
in each cut. For two alternatives with key $xj$ at $x$, their other terminals
$a,a'$ are distinct. Given $x$, the events require $a$ opposite $x$ and $i$ equal
to $x$, and analogously for the second. The intersection has probability at most
$1/8$, even if the tips agree. Hence the credit in each cut is at least $3/8$
with two or more.
\end{itemize}

For a shared red select one shared entry and no other proposal there. In $E$ open
both crossing singletons and buy the red when needed, saving $1-H(2)=5/8$. Under
separation do the same in $G$. In general for busy size at least three with no
guard do the same. With a guard open each when crossing with the red also
crossing, guarding the other singleton. This gives at least $1/4$ in total, since
each guard has a fresh endpoint. Request one representative credit in this case.
For busy size two the last rule in Section~\ref{sec:block} gives at least $1/4$
in total without representative credit.

\subsection{Paying for the light lists in general graphs}

Group payments by red unless specified. Charge each long entry $e$ and each
shared entry $e+\mathbf1_{n=2}/8$ before weighted opening and representative
savings. The representative credit is $9/80$. At a shared red prefer an entry of
size $n\ge3$. The selected entry can afford $3/8$ even without that preference,
using in the three cases $5w/8$, $5e/8+g/4+9/80$ or $1/8+5e/8+g/4$ in addition to
$e$. With two entries at most four contacts cost $H(4)=15/32$. Even the guarded
case has $2e+5e/8+g/4+9/80=157/320$ available. With three or more entries use
$H\le1/2$.

Each distinct owner has $1/2+e$ available for both entries. Start each at
$49/160$. Call a red lone if it contains just one distinct entry and nothing
else, and call a red mixed here if it has one distinct entry and one or two long
entries only.

\begin{itemize}\setlength{\itemsep}{2pt}
\item If both reds are lone, reserve both. If one is lone and the other mixed with only
restricted longs, reserve both, using \emph{only} the proposal keyed by the
singleton on the lone red. At each reserved lone entry the missing $11/160$ for
$H(2)$ comes from an unrestricted opening ($e/4+g/8$ suffices) or the restricted
key budget below.
\item If one red is lone in any other case, cancel both proposals, assigning $3/8$
there and $19/80$ on the other. With neither red lone cancel both and retain the
equal allocation.
\item Two distinct entries on the same red cover $H(4)$ even at $19/80$ each, with
another entry sufficient for $1/2$. A distinct and three or more longs suffice as
well. At a mixed red with an unrestricted long open one such long. Its credit at
least $e/2+g/4$ suffices even with the smaller allocation (two tests use the
representative credit). At a mixed red with only restricted longs the distinct
allocation is $49/160$. Two longs already suffice. With one long the deficit for
$H(3)$ is $3/160$. Designate the long singleton $\mathrm{SSR}$ there. If contacts
coincide $H(2)$ suffices without designation.
\end{itemize}

\paragraph{Long entries alone.}

At a pure long red containing an unrestricted entry select one such proposal. For
$q$ entries, $qe+e/2+g/4$ pays $H(q)$ except at $q=2$, short by $7/640$. With two
unrestricted entries choose dynamically in $E$ to gain another $e/4$ since
distinct blanks have independent crossing bits. Keep the fixed choice in $G$.
With a restricted second entry designate its singleton $\mathrm{SSR}$ for the
deficit. All these designations are used only in $C$.

\paragraph{Matching reds to keys.}

Match the remaining pure long reds to their restricted keys by a maximum
bipartite matching. Use K\"onig's vertex cover of the same size,
obtained as follows. From unmatched left vertices follow unmatched edges forward
and matched edges back. No unmatched right vertex is reached, and unreached left
and reached right vertices cover every edge with one endpoint per matched edge.
Assign every incidence to a covering endpoint, including its matched incidence.
Use the matched long openings only, worth $w/2$ per match.

\paragraph{Merging sole triggers.}

At a covered key start the assigned long contacts as individual accounts. At a
covered red group the assigned contacts by that red, coalesce any duplicate
triangles within that red account (retaining the matched contact and its
orientation, while keeping the original multiplicities for the price
allowances), and test just its matched contact at the matched key. Add all
reserved restricted distinct entries at their own keys, also where no long is
matched. At a key, if several tested contacts are each the sole trigger in their
account, buy their common partner instead. With $r_i\le q_i$ distinct triangles
in the $i$th account, the sole-trigger probability is at least
$p_i=2^{-r_i}\ge2^{-q_i}$; since the partial derivative of
$\frac12(\sum_i p_i-1+\prod_i(1-p_i))$ with respect to each $p_i$ is
$\frac12(1-\prod_{j\ne i}(1-p_j))\ge0$, the saving is at least
\[
 \tfrac12(\sum_i p_i-1+\prod_i(1-p_i)),\qquad p_i=2^{-q_i}.
\]
Given the partner crossing with its colors fixed, the tested red endpoint and
every other tip of a distinct triangle in its red account must have the color at
the off-demand end of the partner. These are distinct free bits within each
account. Across accounts failures are decreasing events in the same bit
orientation. Their joint probability is at least the product, by induction
conditioning on the last bit and applying the two-point covariance inequality to
the conditional means. This proves the saving without disjointness of accounts'
vertex sets.

Indeed, if $N$ of the tested contacts are sole triggers, the saving
is $N-\mathbf1_{N>0}$. Taking conditional expectations and multiplying
by the probability $1/2$ of a crossing gives the displayed bound.

Put $a_0=11/80$. For $i$ individual longs and $j$ distinct entries cover
$ia_0+ja_0/2$ by the saving and $w/2$ if $i>0$, otherwise by the saving and $w/4$
or $3w/8$ for one or multiple proposals. For one red of $q$ longs and $j$
distinct entries cover $H(q)-qe+ja_0/2$ by the saving and $w/2$. Direct
substitution for $0\le i,j\le11$ and, in the second test, $1\le q\le6$, verifies
these inequalities on the initial ranges. After ten accounts of size at most
two, the next increment for size $r=1,2$ is at least $2^{-1-r}(1-(3/4)^{10})$.
In the red test $q\ge6$ pays for three extra deficits with the opening, then
each increment is at least $(1-(3/4)^3)/8$.

\subsection{Paying for the light lists under separation}\label{sec:lightsep}

There are no distinct entries. At a shared red there is only one shared entry,
since the associated four-clique contains its single and a second such single
cannot lie in that clique. With zero or one further long entry use $H(2)$ or
$H(3)$ against $e+5w/8$ or $2e+5w/8$. With two or more further entries the funds
suffice by $H(4)$ then $H\le1/2$. Size $n=2$ already has enough. Otherwise for a
deficit designate a shared singleton $\mathrm{SSR}$ if present, requesting at
most $1/116$ for the size-three group and $L_0$ for size two. In fact size two
needs only $3/8-e-5w/8<1/32$. If both are $F$ use the shared auxiliary offer in
Section~\ref{sec:offers}.

At pure long reds with unrestricted entries use one of them, otherwise match as
above. Group assigned contacts directly at their covering endpoint. A matched or
selected proposal with a guard requests $3/29$ in Section~\ref{sec:offers} and
otherwise gets both half openings. For $q\ge1$,
\[
 H(q)\le qe+e/2+g/4+3/29 .
\]
Without guard $qe+w/2$ suffices except when $q=2$ (check through seven). There
the deficit is at most $1/116$. If either contact is $\mathrm{SSR}$ designate
one. Otherwise both proposals at the red are unrestricted and we can choose
dynamically in $E$ as above. This concludes the light accounts subject to the
next two sections.

\section{Why the block cuts cover every triangle}\label{sec:block}

First use the original markings. The only difficulty specific to
the second block cut is that two spines at one donor are movable.
We will change the marking for one triangle at a time.

Buy the block purchases and all $\mathrm{B}$ except $U$ and $V$. Pay all
$\mathrm{S}$ outside a set of possible openings. In each application below a
single exposes at most one edge to a given external triangle, since two edges of
a single force its own face. We prove that an external triangle through an unpaid
$\mathrm{K}$ edge is impossible apart from $\mathrm{VVK}$ with opposite gifts.
Red cases are already covered by Section~\ref{sec:release}.

\paragraph{Zero or one opening.}

With no opening, three one-point releases and insertion would tie with fewer
blocks. Repeated real gates from one book would force its tip pair, paid in
$\mathrm{K}$. For distinct releases, a $\mathrm{K}$ incident with $V$ cannot be
in its donor. Two incident $V$ work together unless their gifts are opposite. An
incident $U$ cannot draw from the $V$ recipient. The compatibility checks for two flexible edges of Section~\ref{sec:release} apply.

With one open edge $ab$ of $abx$ assume the two other demands have disjoint
contacts. Remove the owner and insert the triangle $abc$, releasing its two other
edges. Neither chosen contact can use that triangle. In particular if $ac$ is
$\mathrm{K}$ and $bc$ flexible, using $bc$ in a contact on $bx$ requires red
$cx$, giving $\mathrm{SKR}$ on $acx$. This argument includes a $V$ as the
flexible edge, which cannot be a contact edge anyway. For two $\mathrm{K}$
releases the contacts repay two. For one $\mathrm{K}$ and one $F$ use strictness
of Section~\ref{sec:release} on that $F$ and the $F$ contacts, at most three
requests. No $U$ and its gift both meet the owner. This allows one point for the
inserted triangle's $F$ and two per $F$ contact. For one $\mathrm{K}$ and one $V$
count $V$ as a normal spine in Section~\ref{sec:release} with its virtual request
charged one at the separate block. No other request uses this block and the
strictness proof still works (that virtual request goes out of the books,
precluding a closed collection without slack). Equality always reduces $c$.

The one-opening hypothesis holds for every opening in Section~\ref{sec:light} and
every rich blank. Choose different reds on the two remaining demands. Both lists
are nonempty and at least one has size at least two.

\subsection{Two openings}

Suppose $ab,ac$ from $abx,acy$ open and $bc$ is an unpaid $\mathrm{K}$ edge.
Remove both singles, release $bc$ and insert $abc$. The deficit is four. The
remaining demands form the path
\[
                          bx,\ xa,\ ay,\ yc.
\]
The five vertices are distinct by edge-disjointness. Importantly \emph{neither
$by$ nor $cx$ can be red} by $\mathrm{SKR}$ on $bcy$ or $bcx$. This eliminates
internal obstructions that would otherwise complicate the path argument. On $bx$
an internal contact with tip $c$ would use $\mathrm{K}$, and one with tip $y$
needs red $xy$. On $xa$ the tip $c$ would need red $xc$, and $y$ needs red $xy$.
Reverse the path for the other side.

If $xy$ is red, take $axy$ for three points. An end demand has an external
contact unless both ends are singletons on red $xy$. For a shared pair its
remaining singleton red touches the opening, which $xy$ does not. For any other
singleton end this red is used at only one owner with that opening by the red
selection in Section~\ref{sec:light}. Thus the double loss is impossible. An
external end choice supplies the fourth point.

Otherwise every choice has an external tip. Consecutive demands must choose
different tips and these are the only possible collisions. On each side view the
middle demand ($xa$ or $ay$) as having the list of tips that allow some different
tip at that side's end. This list is nonempty. It has size at least two if the
end has size at least two and the middle does too, or if the middle has size at
least three. The following describes all forced middle choices.

\begin{itemize}\setlength{\itemsep}{2pt}
\item When the middle is itself a singleton, a shared pair forces the red to be
incident to $a$ since it is shared with the opening. For the other kinds the red
may be at $a$ or the other endpoint. In every case the red is used by at most one
selected owner. In the nonred-at-$a$ case the key is precisely the one used for
pairing.
\item If an end singleton shortens a two-element middle list, the owner cannot be rich
or of lengths $1,\ge3$. For a shared pair the end red does not occur on the busy
list, so there is no loss (in the shared pair $abt_1,bxt_1$ with red $bt_1$, both
$at_1$ and $xt_1$ are nonred, so $xat_1$ has no red edge). For distinct pairs the
forced middle contact has the red shared with the opening, incident to $a$, again
unique among selected owners.
\end{itemize}

Different middle choices and then the two end choices give four disjoint contacts
avoiding $abc$, worth at least four by Section~\ref{sec:release}. If the two
middles are forced to the same tip $v$, $av$ cannot be red by the reservation of
reds. In particular even a sole proposal on the lone side of a mixed distinct
owner reserves its other red. Thus we have the same key, at $a$, on two long or
distinct proposals. On each side take the compulsory middle and a compatible end
(on a distinct side the indispensable busy contact).

\smallskip

\emph{Three-contact exchange.} If $av$ is $F$, keep one middle and both ends. If
it is $\mathrm{S}$, at least one of these two proposals is unrestricted, so an
indispensable end is $F$. Keep that side's middle and both ends. In either case
three hits include an $F$. The ends need not be compatible with each other's
tips, since their demands are disjoint and tips external. A double between a
middle and either end is impossible since the same middle partner occurs at both
owners, and a $U$ and its gift cannot both meet one owner. If the two ends
request a double, change the end on the side whose middle was discarded. It has
at least two choices even on a distinct side, and only one uses the prohibited
edge. Thus Section~\ref{sec:release} gives at least four. All ties reduce the
number of blocks. This proves the simultaneous rule. Two openings at one owner do
not occur together in an external triangle and the third purchase covers its own
triangle.

\subsection{Changing one marking}

In $E$ allow every rich blank. In $G$ use the further restrictions below. For red
exclusions without $\mathrm{S}$, and $\mathrm{K}$ with no openings, temporarily
mark the needed recipient spines, one per donor by disjointness of $U$ and $U'$.
For two openings at $\mathrm{K}$ the same proof as before works on the original
markings. For one opening at $\mathrm{K}$ with an extra $U'$, or any new red
contact using $U'$ there, switch just that donor. At most one old contact of the
owner disappears.

For a rich blank the other lists still admit distinct reds if at least one had
length three or more. For a large owner both still have at least two, so a new
contact on the blank would give three distinct representatives. For a short owner
a new contact requires the loss of a short-list $U$ contact and must have the red
of the surviving short contact. Indeed the other list still has at least two, and
if no short choice was lost both lists have at least two. This also shows that at
most two new contacts occur.

For a shared opening with $n\ge3$ the other singleton survives the change
whenever the $U'$ in question is unpaid, by the guard. At least two busy choices
survive. For one opening at $\mathrm{K}$ this suffices. A new contact on the
opening would use a different red from the shared one, giving three distinct
representatives since no busy choice uses the shared red. For a distinct opening
the two indispensable contacts both survive, paying for $\mathrm{K}$. A new red
on $ax$ is neither $ai$ (already used) nor $bj$ (not incident), so again three
representatives result.

Under separation no collision of contacts on the same owner can involve $U$ or
$U'$, since the spine already belongs to a four-clique all of whose edges are in
books. Hence every rich blank stays open. Both medium lists still admit distinct
choices even if one lost a choice, and no new contact can meet one of these
choices. At a shared pair neither singleton can be lost and at least one busy
choice survives even for $n=2$. It avoids the shared red. At a long entry the
guarded singleton and at least two busy contacts survive. In each case the
disjoint choices suffice for $\mathrm{K}$ and rule out a new contact because it
cannot collide with them.

\subsection{Short owners with new contacts}

Let $y$ count short owners whose blank has a new contact when the extra
spines are allowed. Call their blanks the $y$ blanks.
Keep these blanks closed in $G$. Their entire blank cost will be recovered in the
deterministic cover. Write $abx$ with blank $ab$, short list on $ax$ and new
contact on $ab$. The lost $U$ on $ax$ avoids its donor on both endpoints by
Section~\ref{sec:release}. The new red is shared with the surviving short contact
and therefore has form $ai$. So the paired $U'$ is $bi$ and \emph{the donor
misses the entire owner}. No $F$ on $bx$ can have this association, since the
same $U$ cannot occur again. Thus any such $F$ must share the lost witness's red
by Section~\ref{sec:release}. There is at most one, and at least two
$\mathrm{SSR}$ contacts are available. No option on $ab$ is possible. Use the
lost $U$ on the original marking and a disjoint $\mathrm{SSR}$ on $bx$ in the
same-owner argument of Section~\ref{sec:options}. No gate of that donor can be
incident to the blank.

\subsection{Additional safeguards in general graphs}

A crossing medium blank in $G$ can open whenever all $U'$ edges giving new
contacts there are monochromatic. For $\mathrm{K}$, after one switch one list
still has two and the other at least one. For a new contact, a list must lose a
$U$ and the new red must coincide with its survivor. As for $y$, the donor of the lost $U$ then misses the whole owner. Every $F$ on the opposite demand must share
the lost red. Consequently there are at most two new contacts (two losses on one
side exclude any on the other, and otherwise at most one per side). With two
there is an $\mathrm{SSR}$ on the owner. Conditional on crossing, each new tip
supplies one independent test, giving at least $1/4$ with at most one new contact
or $1/8$ with two. The latter owners obtain an additional credit in
Section~\ref{sec:offers}.

For a selected long opening guard the singleton and in addition require any other
new $U'$ contact on the blank to have its $U'$ monochromatic. When the singleton
survives and the busy list retains at least two, the $\mathrm{K}$ proof works and
a new contact must repeat the singleton red. There is at most one such triangle.
In the two-test case write the blank as $ab$, singleton on $ax$, busy $bx$. The
red is $ai$ and the singleton $U$ is $xi$, so its red does not touch the busy
demand. The new spine $bi$ is different from the guard, which avoids $x,i$ and
has a fresh endpoint. Thus the opening credit in $G$ is at least $1/8$ with both
tests and $1/4$ otherwise.

Finally for a selected shared pair with two busy contacts, open each crossing
singleton in $G$ when the common red crosses and the other singleton is guarded
as needed. Require also that any new $U'$ there not already blocked by this guard
be monochromatic. A surviving singleton and even one busy contact suffice for
$\mathrm{K}$. Such a new $U'$ requires loss of a busy $U$ and repetition of the
remaining busy red, since the shared red cannot be reused on that opening. In
$abx$ with busy $ab$ and shared red $xi$, a survivor red $aj$ can cause a test
only on $ax$, for $xj$, and similarly at $b$. In total at most two such tests
arise. If $t$ occur at $ax$, the opening probability is at least $2^{-3-t}$.
Indeed fix $ax,xi$ crossing. The guard paired to $bi$, if present, touches $a$ or
$x$ with a fresh endpoint, and it cannot impose an opposite prescription on any
$j$ since $aj$ is red. This gives a preliminary sum of at least $1/8$.

For the last estimate, when a guard is present there is no busy $F$ at all by the
donor argument in Section~\ref{sec:offers}, hence no new tests beyond guards.
Without guards each probability is at least $2^{-2-t}$. Two tests distributed
between the openings therefore give at least $1/4$ in total, as do guards alone.

At every opening of a contacted demand an original trigger is either ruled out or
paid by the red repair. A red-free triangle outside $\mathrm{K}$ is hit by a
compulsory or monochromatic purchase. Each temporarily changed marking is used
for the individual triangle under examination, while the set actually purchased
is fixed throughout. The only unpaid $V$ risks are $\mathrm{VVR}$ or
$\mathrm{VVK}$ for opposite gifts, for which buying the remaining edge when both
spines cross costs at most $1/4$ per pair. The same pair determines at most one
triangle. Thus before $\mathrm{S}$ savings the block prices are $3s+3a+2c+Z-X/4$
less $k/2$ in $E$ or $\ell/2$ in $G$. These arguments use a switch only to prove
exclusions. They never require simultaneous rotations of two spines of one donor.

\section{Coordinating withdrawals in the full cut}\label{sec:offers}

It remains to realize the savings charged to the full cut. A promise
can be withdrawn if all conflicting demands are kept or repaired.
We first bound how many of these conflicts can occur. We then pay for
the conflicts that remain, including those caused by the light lists.

\subsection{Opposite witnesses}

Call a join lost by a witness if it uses the witness red. Each witness loses at
most one join on the specified other demand. Consider two owners joined through
their long demands, each with two $F$ witnesses on its short demand. We use the
following argument also for any two surviving witnesses per side opposite a join,
provided the joining lists have length at least three.

\begin{lemma}[Two surviving witnesses on each side]\label{lem:survivors}
Suppose each of two joined owners has two $F$ witnesses on a
second demand, disjoint from the join. If both joining lists have
length at least three, the witness demands meet at the common
terminal and have the same pair of tips.
\end{lemma}
\begin{proof}
Write the join as $oac$ on $oab,ocd$. We claim that the two demands are $ob,od$,
with common tips $u,v$ and common edges $ou,ov$, each either $F$ or red.

Every edge-disjoint pair across must have the same associated book and identical
or opposite-page associated gates. Make a bipartite graph on the two lists with
these disjoint pairs as edges. If it is connected, all four associations
coincide. Each side must use two real gates on opposite pages by
Sections~\ref{sec:release} and~\ref{sec:options}. One common gate on each page is
forced whenever there is a comparison on that page, since distinct mates would
allow a gain.

If the demands are $ob,od$, neither list can have a tip in the other owner, as
the edges from $o$ there are $\mathrm{S}$. Thus intersections are exactly common
tips. Unless the two tips coincide as sets, at most one pair fails to be
disjoint. In that event the graph is connected. Each side uses opposite gates
incident to a single spine end, since a real pair on one demand meets its book at
one vertex. At least one same-page comparison forces equal gates, hence the same
spine end on both sides and both gates coincide. Both pairs would intersect, a
contradiction.

For $ob,cd$ there are no intersections, since $ob$ has outside tips and the
demands are disjoint. For $ab,cd$ no tip $c$ or $a$ respectively is possible by
the no-loss hypothesis. At most the pair using tips $d,b$ can meet. In either
case the same connected argument forces two intersections, impossible. This
proves the claim.

For two survivors per side the same proof works after losses because a surviving
tip $c$ on $ab$ or $a$ on $cd$ would use the joining red. In particular, a demand
with a loss misses $o$, precluding the common-$o$ conclusion. For three witnesses
against two, with all surviving, apply the result to every two of the three to
get an impossibility.
\end{proof}

\paragraph{Savings from common edges.}

In general graphs, on the short owners whose short list consists of two $F$
contacts take a maximal matching of joins on long demands without losses. Use
both common edges in the full cut. When only the first contact triggers on
each side, replace two purchases by the common edge. For $ou$ nonred prescribe
$o=0$, $u=b=d=1$ in color notation. For $ou$ red prescribe $o=u=0$, $b=d=1$. In
either case choose $v$ to prevent both other triggers (one for red $ov$, zero
otherwise). Including complements gives $1/16$. The \emph{other} sole trigger
gives a disjoint event of the same probability. This saves $1/16$ per endpoint,
enough in general. Denote the remaining owners of this kind by $V_s$ (unrelated
to the marked spines). Their competing long demands have a loss on at least one
side of every join. The long list is $F$-free by Section~\ref{sec:options} and at
most two losses are possible.

Under separation use the same no-loss joins but take connected components. On a
component of size at least two the common vertex and the two common edges propagate.
Indeed the short and long demands have only one common endpoint, which must be
this vertex. For size $m\ge3$ pay on the two common edges when needed for at most
$2H(m)$, saving at least $mL_0$ against $3m/8$ (test three, then use $2H\le1$).
Keep all remaining such owners as $V_s$, with at most one no-loss neighbor each.
Their long lists are $F$-free by Lemma~\ref{lem:collision} and have at most one
loss.

\subsection{Further offers}

A center is the $F$-free demand of a concentration. Use three fixed $F$ contacts
across it. Besides centers and the two regular demands at each unpaid active
owner, use the following auxiliary offers on busy demands.

\begin{itemize}\setlength{\itemsep}{2pt}
\item Use $V_s$ with requirement $L_0$. Under separation also use the shared owners called
for in Section~\ref{sec:light} with two $F$ singleton contacts, denoted $H_s$,
charging at most $L_0$. Both contacts are real with different books by the
separated collision argument. Neither can lose a join because the red misses the
busy demand. No busy $F$ can compare with both books.
\item Use representatives for the credits of Section~\ref{sec:light}. In general these
are the selected guarded shared entries with busy size at least three and
selected two-test longs. Under separation they are the selected guarded longs. Use
one fixed guard witness per representative. Their reds are distinct. Request
$9/80$ or $3/29$ respectively.
\end{itemize}

Write a guarded shared owner as $abx$, busy $ab$, shared red $xi$, remaining
singleton contact on $ax$ using $U$ edge $ai$, paired spine $U'$ meeting $bx$.

No vertex of $ab$ lies in this donor. This holds for $a$ automatically. If $U'$
touches $b$ it holds for $b$ as well. Otherwise $U'$ touches $x$. The gifts are
disjoint since a common endpoint would give $\mathrm{PPR}$ with $xi$. Both
endpoints of one gift see $a$ by gates, and both of the other see $x$ by gates,
excluding $b$ by $ab,bx$ $\mathrm{S}$. Thus no busy $F$ contact exists. It cannot
reuse $U$, cannot have the same association otherwise, and cannot share the red
$xi$.

The same donor exclusion works for a guarded long with blank $ab$, singleton $ax$
and busy $bx$. The donor misses $a,x$. If the paired spine touches $b$ we are
done. Otherwise it touches $a$, so $U$ uses $x$ and its red runs from $a$ to the
other $U$ end. The gifts must be disjoint by $\mathrm{PPR}$ and all four donor
vertices see $a$ or $x$ by gates. Thus $b$ is outside. Under separation a collision
with $U$ is impossible, and in the general two-test case the red misses the busy
demand. Hence all representative offers are $F$-free and their chosen witnesses
never lose a join. Two joined representatives must use the same $U$ by
Section~\ref{sec:release}. Each owner contains an $\mathrm{S}$ edge between $U$
and its paired spine, so there are at most four per $U$. In general the chosen
$U$ endpoint lies on the busy demand for both kinds of representatives, and
opposite endpoints cannot join since that would require $U$ red. Thus each
representative has at most one representative neighbor in general, three in
separation.

\subsection{Paying for options before choosing withdrawals}

First process centers, then auxiliary offers, then regular owners. A payment for
neighboring owners covers all their options not already hit by gifts. Retire
those owners and omit their offers. Use actual purchases or the stated upper
bound, whichever is convenient for accounting. One join per adjacent active owner
suffices for all incidence counts. Indeed two give six for six and one option
makes a strict gain. No two regular owners left in competition can have multiple
joins either.

For a center with three different associations each active neighbor requires a
loss by Section~\ref{sec:options}, hence at most three, or one under separation.
Leave these neighbors present. With two witnesses in one book, \emph{two}
payments suffice even in general by Section~\ref{sec:options}. Count $N$
present regular neighbors. For a repeated book retire the neighbors when $N\ge3$.
Always offer the center.

For an auxiliary offer with $N$ present regular neighbors retire them and omit
the offer if $N\ge k_0+1$ in the next table. Otherwise retain the offer. A
repeated book refers to the associations of the two short contacts. All auxiliary
offers are $F$-free.

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Setting and offer & Cap & $k_0$ & Requirement $Y$\\
\midrule
general $V_s$ & 4 & 6 & $L_0$\\
separated $V_s$, repeated book & 2 & 3 & $L_0$\\
separated $V_s$, different books, or $H_s$ & 3 & 5 & $L_0$\\
representative & 1 & 2 & $9/80$ or $3/29$\\
\bottomrule
\end{tabular}
\end{center}

For a representative use its $U$ allowed set with both gifts already paid. For
$H_s$ use either allowed set. For $V_s$ a single short witness allows three gates
and at most one exceptional blank. Under separation at most one loss is possible so
choose an unlost witness. With a repeated book the two real gates are on opposite
pages at one spine end by Section~\ref{sec:options}. The two-gate center argument
including its one-loss refinement uses only these two witnesses and the long list
of length at least three, so cap two suffices here. Each threshold gives
$w(N-\mathrm{cap})\ge JN+Y$.

\paragraph{Regular owners.}

For regular owners order the $F$ counts $i\le j$. Count the owner itself and all
present regular neighbors on both demands. If this count reaches $T$, retire this
set and repeat. Use both demands of all remaining active owners as offers and buy
their individual blanks in $D$.

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
$(i,j)$ & Cap & $T$ general & $T$ separated\\
\midrule
$(0,0),(0,1)$ & 9 & 15 & 16\\
$(0,2)$ & 8 & 13 & 14\\
$(1,1)$ & 6 & 10 & 11\\
\bottomrule
\end{tabular}
\end{center}

No other rows occur by Section~\ref{sec:options}. Here are the payments.

\begin{itemize}\setlength{\itemsep}{2pt}
\item Buy one blank and all gates of one option support for $(0,0)$ or $(0,1)$ by
Section~\ref{sec:options}. For $(0,2)$ every own option meets the book of a fixed
witness, so the eight gates alone suffice.
\item For $(1,1)$ with a common red neither witness loses a join. Buy both allowed
sets. With different reds both witnesses would have to be real by
Section~\ref{sec:release}. As in Section~\ref{sec:options} unless both gates use
the extra $x$ of $abx$ the tips $a,b$ give both repetitions, impossible here. But
two opposite-page gates meeting at $x$ put $x$ on the spine and neither blank
terminal in the book. No option can use this book, contradicting the same-owner
rule.
\end{itemize}

Each step pays $JN$ out of $w(N-\mathrm{cap})$. At the end regular degrees total
at most $T-2$ per owner. Inactive regular owners and those set aside without
purchases have $w\ge J$.

\subsection{Bounding incidences between offers}

These counts concern actual offers after retirement and exclude the short
$\mathrm{SSR}$ designations handled below. Use the witness comparisons even if a
busy list has many more contacts.

\smallskip

\begin{itemize}\setlength{\itemsep}{2pt}
\item No $H_s$ can join another auxiliary or center. Write its owner $abx$, busy $ab$,
red $xi$ and real partners $ai,bi$ in different books. A joined owner through $a$
cannot contain $b,x,i$ as all are adjacent to $a$ on edges already in use. A
surviving witness opposite its join must meet one of the two contacts or compare
disjointly with both books, impossible. It can meet only at $ai$, using a demand
through $a$ with tip $i$. This requires a real gate, so it cannot be the
representative witness. Only one witness on one demand can do this, and a loss on
such a demand is impossible since it contains $a$. For a second shared owner the
two witnesses also cannot both meet at this one gate, and neither can lose its
red.
\item A center can meet an auxiliary only by a loss at the center. With three surviving
witnesses, two survivors across are impossible by the three-against-two
comparison. With just one survivor across use the following argument.
That witness can intersect at most one of the three, by the same tip geometry as
in the proof of Lemma~\ref{lem:survivors}. The other two must be real opposite gates at a common spine
end in the same book. The survivor must be $U$ since a real gate cannot equal a
gate in a disjoint comparison on the same page. Thus one of the two gates is its
gift. The center witness demand consists of that spine end and a vertex red to
both book tips. Neither vertex can be on the $U$ demand. The former is in the
donor. The latter is red to a gift tip. Neither $U$ end can be red to a gift tip
since each sees both by gates. The other endpoint of the $U$ demand has a red
edge to a $U$ end, so redness to a gift tip there would give $\mathrm{PRR}$. The
survivor has to intersect one of the three, since three disjoint comparisons
would force all three into one associated book. To intersect one of the three
with disjoint demands requires the $ab,cd$ case and the tip $b$ on $cd$ in the
notation above. Then $b$ is the outside tip of the $U$ contact, hence itself on
$U$. But $b$ is either a spine end in the donor or red to a gift tip, both
impossible for a $U$ end. This proves the loss assertion. Centers are mutually
unjoined.
Thus there are at most three such incidences, or one under separation. Together
with regular neighbors this gives at most five for a nonretiring center in
general (three if all books differ since even regular incidences then need
losses), at most three in separation.
\item Under separation a retiring center with an auxiliary neighbor has cap \emph{one}. If
the loss is at one of the two real witnesses of the repeated book, all regular
options use the other gate by Section~\ref{sec:sep}. Otherwise both reals survive.
Two survivors across are impossible, since the center demand with a loss misses
the common vertex. A single survivor across must compare disjointly with both
reals. In detail, label the join $oac$ and center witness demand $ab$ with loss
$abc$, so $bc$ is $F$. For opposite demand $od$ there is no intersection. For
$cd$ a surviving intersection requires tip $b$ on $cd$ and $d$ on $ab$. If the
opposite side lost a witness, $ad$ is $F$ and $abcd$ would be a second
four-clique on $ac$ besides $oabc$. If there was no loss the lone witness is $U$
and cannot use the common edge $bc$ as $U$, since it is already in $oabc$ (and
$bc$ is not red). A disjoint comparison with both opposite gates forces a $U$
with gift equal to one of them, so only one gate costs anything.
\item Among $V_s$ every join has a loss except the possible one no-loss neighbor per
owner in separation. Charge losses on these joins or at $V_s$ against a
representative to the same allowance (two in general, one in separation). For a
remaining $V_s$ to representative join, the $U$ witness meets at most one short
witness by the tip geometry above. If it meets at $U$, the other disjoint witness
must have the same donor, impossible on a demand avoiding that donor. If at red
there are at most two such representatives by distinctness of their reds. If
disjoint from both, the two real gates use the same book and the $U$ comes from
that donor, giving at most four more. Thus a repeated book has at most six such
incidences, different books at most two.
\end{itemize}

\subsection{Repairing a contact at its other demand}

We now settle the designations of Section~\ref{sec:light}. On each short list with an
$\mathrm{SSR}$ designate one for $L_0$ (with the separated two-$\mathrm{SSR}$
rule below). In general a medium owner with at most one new test has
$e+e/2+g/4\ge1/4$. With two tests designate an $\mathrm{SSR}$ for at most $L_0$,
since $e+e/2+g/8+L_0\ge1/4$. A separated medium has $e+w/2\ge1/4$. Short $y$
owners recover $w$ against a lost $g/2$ in addition to the ordinary short
account. Use one designation per affected group. A group is the set of contacts
paid on a common demand, red or partner. Duplicates within a group only reduce
cost. In particular a duplicated $\mathrm{SSR}$ within one group already lowers
$H(q)$ to $H(q-1)$, enough for that designation.

Under separation treat a two-$\mathrm{SSR}$ demand of the short or small kind
described above as follows. If it meets a center, designate one contact \emph{to
a center}, retaining the other instruction even if that other contact also meets
a center. Otherwise offer the demand as a vertex $W$ with a crossing promise,
requiring at most $J$ including its $1/8$ increase. This alternative is used
whenever the two-$\mathrm{SSR}$ demand needs a saving. Thus $W$ has at most two
incidences, none with centers. In $(1,2)$ with a singleton $\mathrm{SSR}$ one can
simply designate that singleton.

When the partner is not offered drop the designated instruction. Its partner has
a promise or an instruction repairing this contact. In particular a sole-trigger
merger at a key replaces the instruction only with an actual purchase on the
contact. For a group of size $q$ the saving is $2^{-1-q}$ relative to the
allowance. For mutual designations drop only from the smaller group. In general
this pays both requirements, at most $13/320$ apiece for sizes one and two or
$3/160$ for size three. Under separation size three needs at most $1/116$. Size one
paired with anything suffices, as does a pair of size three. For two size-two
groups one drop suffices unless their requirements sum to more than $1/8$.

The last possibility needs at least one short group (two small light requirements
sum to $2(1/8-e)<1/8$). The other is short or small, since shared and pure long
requirements here are at most $1/32$. A two-$\mathrm{SSR}$ designation to a
center does not occur in a mutual pair. The short has an $F$ besides the join.
Write $oa,oc$ for the competing demands and $ac$ for their red. If both other
contacts are $F$ on their respective demands, their tips differ. Otherwise the
same tip $t$ gives either $ot$ $F$ with $at,ct$ red ($\mathrm{RRR}$) or $ot$ red
with $at,ct$ $F$ ($\mathrm{FFR}$). If the other group is a red pair from three
singleton lists, its other tip cannot be the short $F$ tip either. Both $at,ct$
would be nonred and $ot$ red, giving a second contact on the singleton. Thus when
the join triggers, the two other triggers use distinct free bits. Drop a
redundant purchase whenever at least one of the two groups has no other trigger.
This saves $3/16\ge2L_0$.

For a designation with an offered partner use the rules below. A group paid on a
common edge has one more possible trigger per outside tip. In particular for a
red group, given the red monochromatic, each other trigger requires its tip
opposite that common color. For a group at a key the common edge is the partner
itself.

\emph{General graph.} Add a pendant vertex to the partner. Provisionally buy the
group edge when crossing for nonred or monochromatic for red. The increase over
$H(q)$ is $2^{-1-q}$. Offer to cancel it if bought and none of the other contacts
triggers. The pendant is adjacent only to its designated partner. If selected,
the only possible unpaid trigger is covered by the retained partner. Given the
common-edge colors, the other $q-1$ tests and the partner crossing use distinct
free bits for our demand or red groups. Thus its potential is at least
$2^{1-q}P(1)$, net $2^{-2-q}$. For the partner count the originating demand
crossing as the raw neighbor test. This is necessary when the partner crosses and
the pendant is available. For $q\le2$ the net covers the requirement and $7/320$
extra, and for $q=3$ it covers $3/160$ and $1/80$ extra.

At a center handle size-three designations separately. They are mixed groups with
the singleton of a long owner as designation. Remove that instruction for $1/16$
and suppress the center whenever this contact alone triggers in its group. Given
a center crossing, that event needs the originating demand crossing and both
other triggers absent, probability $1/8$. The two other tips are distinct from
all other raw neighbor tips at the center. Indeed with center $oc$, singleton
$oa$ and red $ac$, either such $t$ has $at,ct$ nonred. A raw neighbor needs $ct$
red or $ot$ red, and the latter gives a second contact on $oa$. When counting
$t_0$ other raw neighbors, pad to at least three by fresh bits. The expected
potential lost per suppression is at most $P(\max(3,t_0))/8\le1/16-3/160$ by the
union bound. This argument does not condition on other suppression decisions.

\subsection{Suppression in separated graphs}

Under separation drop each designated instruction with offered partner and
\emph{suppress the partner} if that contact alone triggers in its group. The
offer is then absent from the independent-set problem and the partner remains
bought. Relative to $H(q)$ we bank $2^{-1-q}$ before paying the requirement. At
least $3/58$ remains per size-two or size-three group, and $6/58$ per singleton.
For size three we may ignore one of the two other tests when bounding the
suppression probability.

Here is the dependence check. Condition on a partner $oc$ crossing, with all its
$F$ tests passed. A neighbor instruction on $oa$ uses the independent bit at $a$,
the \emph{origin}. A request for the partner needs $a=c$ in color notation. For
two-contact groups it needs one further color prescription to prevent the other
trigger. For size three retain just one such prescription, from the other shared
contact. We justify that the further bit is free after the $F$ tests and distinct
from every origin, subject to one exception.

\begin{itemize}\setlength{\itemsep}{2pt}
\item For a pair grouped by demand with second contact $F$ at $t$, if $ot$ is $F$ then
$at$ is red, so $ct$ cannot be red by $\mathrm{RRR}$. If $ot$ is red and $at$
$F$, then $ct$ cannot be $F$ by $\mathrm{FFR}$. Neither case gives a partner $F$
test. A coincidence with another origin is possible only in the second case with
$ct$ $\mathrm{S}$. Then $ct$ has both its join and the contact through $at$.
\item For the two-$\mathrm{SSR}$ instruction directed specifically to a center there
are no $F$ tests. The same argument with $ot$ $\mathrm{S}$ or red shows a
coincidence with another origin again requires $ot$ red and $ct$ $\mathrm{S}$,
with $at$ now $\mathrm{S}$.
\item In a red group the designated demand is a singleton. The extra tip $t$ has
$at,ct$ nonred and $ot$ cannot be red, as that would add a contact on the
singleton. Thus this tip is neither a guard bit nor another origin. For a
size-two pure group on the common $\mathrm{S}$ partner the other contact simply
uses the other singleton's origin bit. This second contact is not separately
designated and is not an $F$ test.
\end{itemize}

\paragraph{Reciprocal pairs.}

In the exception the second origin $ct$ has two contacts and is itself designated
at this partner, so the two groups are demand pairs with common other edge $at$.
Their origins form a reciprocal pair. There is no longer chain since both lists
are full. Such a pair can be settled by keeping the partner and repairing both
other contacts on $at$ for $H(2)$. This leaves $3/8-2L_0$ after both
requirements. It suffices alone for an ordinary demand or a nonretiring center
including three incidences, and for the auxiliary and $W$ accounts below. Other
dropped instructions simply keep their credits. The only higher demand is a
retiring center with no other raw neighbors. For that case, when both originating
demands and all other origins are monochromatic and the center crosses, also
allow the center withdrawal. Neither of the two other contacts then triggers, so
the same repair works. With $k$ further instructions this adds at least
$2^{-3-k}$ and we have
\[
 3/8-2L_0+3k/58+2^{-3-k}\ge4J-w
\]
by testing zero and one, then omitting the last term. Here ``no other raw
neighbors'' excludes designated instructions. If there is a second reciprocal
pair it can just be treated as two further drops.

\paragraph{The activation bound.}

In the absence of a reciprocal pair fix all bits except the origins. Let $q$
count the instructions with singletons counted twice. A singleton always needs
its origin test, contributing one to the number $M$ of active tests. Each other
instruction contributes one if its further prescription holds. Conditional on the
crossing and the $i$ partner $F$ tests, $\mathbb E M=q/2$. The probability of no
request given the fixed bits is at least $2^{-M}$. The $t$ raw neighbors outside
the instructions have different tips from the origins. Their crossing count $D'$
has distribution $\mathrm{Bin}(t,1/2)$ before fixing the nonorigin bits. No
independence between $M$ and $D'$ is assumed.

\paragraph{Sorting the marginal losses.}

Define the activation envelope $B(t,q)$ as a lower bound on $\tfrac12\mathbb E[f_{D'}2^{-M}]$. Start at
$P(t)$ and subtract the greatest possible loss from $q/2$ units of mass. For each
$0\le d\le t$ and $0\le r<q$ make available $\binom td2^{-t}$ units of loss
$f_d/2^{r+2}$ per unit. Take in decreasing order, splitting the last amount.
Indeed the $r$th loss is used on $\{D'=d,M>r\}$, these masses add to $q/2$, and
moving mass to greater losses cannot decrease the total. Thus the separated
payment per vertex, net of designation requirements, is at least
\[
 \Phi_i(t)=\min_{0\le q\le10}\{2^{-i}B(t,q)+3q/58\}.
\]
Larger $q$ pay more than $1/2$ from credits alone. This bound is nonincreasing in
$t$ by coupling the extra binomial bit. More explicitly the greedy masses are
attainable with the stated marginal and mean by nesting the losses for each $d$
in order of $r$. Adjoin an independent extra bit while retaining $M$, then
minimize again. Raw counts at other vertices may still include every suppressed
neighbor. For a reciprocal pair use its direct payment instead of $\Phi$, or cap
the displayed bound at $3/8-2L_0$ where appropriate. In a regular two-demand
account that one direct payment suffices for the entire owner.

\subsection{Adding the incidence charges}

Write $b=4/625$, $z_0=1/500$. In general use $\Phi_i(t)=2^{-i}P(t)$ with ordinary
pendants counted as raw neighbors. An extra incidence at a regular demand costs
$b$. With $r$ extra incidences and degrees $x+y\le T-2+r$, the test is
\[
 \Phi_i(x)+\Phi_j(y)+br\ge J .
\]
Check $x+y=T-2+r$ and $0\le r\le\lceil J/b\rceil$. Each $W$ pays at most $J+2b$
from $\Phi_0(2)$, including its incidences with regular or auxiliary offers.
General pendant credits pay their neighbor rates except that centers are handled
directly. Over the four regular rows the least surplus in the displayed test
is $13110847/327080000$ in general and $61279/59283250$ under separation.
Both minima occur at $(i,j)=(1,1)$ and $x=y=7$, with $r=6$ and $r=5$,
respectively.

A nonretiring general center needs at most $J+5b$. A retiring one needs $4J-w+3b$
using three regular neighbors retired at cost two and at most three auxiliary
comparisons. Larger retirements help. With $u$ ordinary pendants use
$P(5+u)+7u/320$ or $P(3+u)+7u/320$, respectively. Size-three designations were
settled separately. Under separation a nonretiring center needs $J+3b\le\Phi_0(3)$.
With a retirement use $4J-w\le\Phi_0(0)$ without auxiliary neighbors or
$4J-2w+b\le\Phi_0(1)$ with one. In the first case
$\Phi_0(0)=77/232$ exceeds $4J-w$ by $1/232$.

For an auxiliary offer use $k_0$ from the retirement table and $j$ further
incidences, other than the separated instructions already counted through $\Phi$.
Put $\lambda=z_0$ for representatives and $b$ otherwise. The test is
\[
 \Phi_0(k_0+j)+\lambda j\ \ge\
 Y+k_0 b+2bv+(\,b+z_0\,)u+b m+z_0 n .
\]
The budgets on the right are as follows.

\begin{center}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Offer & Losses $v$ & To reps. $u$ & Twins $m$ & Same $U$ $n$\\
\midrule
general $V_s$ & 2 & 6 & 0 & 0\\
separated $V_s$, different books, or $H_s$ & 1 & 4 & 1 & 0\\
separated $V_s$, repeated book & 1 & 6 & 1 & 0\\
representative & 0 & 0 & 0 & 1 general, 3 separated\\
\bottomrule
\end{tabular}
\end{center}

These are upper bounds. A loss pays both rates, and each remaining edge from
$V_s$ to a representative pays both rates at the nonrepresentative end. A twin or
same-$U$ incidence pays its own rate. Center, $W$ and ordinary pendant
contributions cover their respective comparisons. Thus all $\lambda j$ terms on
the left cancel against these funds and all regular debits are funded. If a
direct reciprocal payment is used it exceeds the required right side, including
all these transfers.

These tests are finite rational inequalities. For clarity, in each
auxiliary row let $A$ denote its right side. Substitute the given
fractions for $Y,b,z_0$ and test the integers $0\le j\le\lceil
A/\lambda\rceil$. Beyond that range the linear term suffices.
For general centers test $0\le u\le15$, since
$16(7/320)\ge4J-w+3b$ and $16(7/320)\ge J+5b$.
The finite verifier evaluates each test by the recurrence for $f$
and the explicit sort defining $B$. This proves \eqref{eq:single}.

\section{The deterministic cover}\label{sec:det}

The last price does not use colors. We first show that the purchases
for singles suffice except for triangles of three gates. We then bound
the cost of those triangles by charging each step to an additional
packed triangle.

Buy all spines, block purchases, and all $\mathrm{S}$ except regular blanks and,
in general, the $y$ blanks. Buy the gifts and the regular option payments of
Section~\ref{sec:offers}. Red triangles are covered, and Section~\ref{sec:block}
takes care of $\mathrm{K}$ triangles. There are no options on $y$. It remains to
exclude two of these blanks with a $\mathrm{P}$ and three blanks together, and
then to cover $\mathrm{PPP}$ triangles. Here we cannot assume two $\mathrm{SSR}$
choices everywhere.

\subsection{Ties in the release ledger}

For $q$ $F$ requests let $s_0$ be the slack from the two points per request using
just the refunds of Section~\ref{sec:release}. Include the real $\mathrm{P}$ gate
of a proposed two-blank triangle as a request. We will only need $q\le3$.

At zero slack with $q>0$ a double is necessary by Section~\ref{sec:release}. This
uses two requests, one stranded $U$ and its real gift. With just these two the
donor shrinks and the recipient drops. With a third request its book must be
examined. A third real gate in an otherwise untouched book gives slack, as does a
real gate in the stranded book, since $3+2>4$. Hence a third real at zero slack
must hit the doubled donor on its opposite page. A third request for another
spine would be normal. To be tight it needs a cheap gate and an ordinary real
gate locally, and there is no ordinary real gate. In particular, in every
zero-slack case $q$ minus the number of dropped books is at most one.

With at most three requests, no doubles and one distinguished real gate
$\mathrm{P}$, slack is at least one. If it equals one and $q=2$ there is a
dropped book (two real opposite hits or a virtual and a real on opposite pages).
If it equals one and $q=3$, the distinguished $\mathrm{P}$ must be \emph{in a
book whose spine was requested}. To check this, with no $U$ three real hits leave
at least two slack. With one $U$ its virtual costs one and the two reals must
both hit the $U$ book to leave only one slack. With two $U$ at least one $U$ book
must have zero local slack, which requires the unique real there. This last test
is independent of where the two virtual gates are sent.

\subsection{Paths and cycles}

Delete the owners and insert the proposed $abc$. On a path the blanks are $ab,ac$
and $bc$ is $\mathrm{P}$. On a cycle all three sides are blanks. The owners are
$abx,acy$ and possibly $bcz$. The remaining demands run along $b,x,a,y,c$ or
$b,x,a,y,c,z,b$. The extras are distinct and outside $abc$. An edge from an extra
to the opposite terminal cannot be red, as this gives a contact on a blank, for
example, $xc$ with $ax,ac$. An internal contact therefore uses a red between
extras. In particular no chosen contact needs the proposed $\mathrm{P}$. For each
red between extras take the $\mathrm{SSR}$ through their common terminal, called
a chord. They use disjoint demands. For remaining demands discard internal tips.
An unused demand incident to an extra on one chord loses at most one tip, and no
other internal tips are possible. On external choices different consecutive tips
ensure disjointness.

Each chord earns three, each external contact at least one on average. For a path
include the $\mathrm{P}$ request with the $F$ contacts in the ledger, so with $i$
chords and $j$ external contacts we need $3i+j+s_0\ge5$. For a cycle we need
$3i+j+s_0\ge6$. In a score tie, if attachments are ordinary, the change in group
count is at most
\[
           1+i+\#\{\text{F contacts}\}
           -\#\{\text{dropped books}\}-\#\{\text{removed owners}\}.
\]
Multiple attachments on a survivor give a strict score gain. The group formula
counts each refunded triangle only once.

A useful property of a $y$ owner is that \emph{either} short choice leaves at
least two compatible long $\mathrm{SSR}$ contacts, when not discarding internal
tips. This is immediate if there are three long $\mathrm{SSR}$ contacts.
Otherwise the only long $F$ repeats the red of the lost $U$ of
Section~\ref{sec:block}, so no long $\mathrm{SSR}$ repeats that red. The
surviving short red is off the long demand altogether. Recall that on two demands
of the same owner, equal tips entail a repeated red by $\mathrm{SRR}$.

\paragraph{Three blanks.}

On a cycle without chords choose at least three $\mathrm{SSR}$ contacts. At each
regular owner fix one $\mathrm{SSR}$ on its first demand in cyclic order. These
fixed demands are nonconsecutive. Next choose short contacts at $y$ owners. Each
has at least two choices, is adjacent to its own still unchosen long list and has
at most one other neighbor. Thus it can avoid any fixed neighbor, and two
adjacent short lists can be chosen with different tips. Each $y$ long list has at
least two $\mathrm{SSR}$ contacts compatible with its own short contact and at
most one other neighbor, so choose these next. Every remaining regular list has
size at least three, hence can avoid both neighbors. Now $q\le3$. At zero slack
the group change is at most $1+1-3<0$.

With one chord on the cycle the four remaining demands form a path. To see that
the interiors are unaffected by discarding internal tips, observe that their
extra is on neither end of the red chord. The end lists have at least one
external choice each. Use one end and both interior demands, avoiding doubles as
follows.

\begin{itemize}\setlength{\itemsep}{2pt}
\item If the interior owner is regular, start from either end with an external contact.
Fix an $\mathrm{SSR}$ on the farther interior demand. Choose a near contact
avoiding those two tips, possible with at least three choices. Consecutive
external contacts cannot form a double. In a double neither $F$ edge could use
their common demand vertex, since every cross edge between the $F$ edges is
$\mathrm{P}$ and the two other demand terminals have $\mathrm{S}$ edges to the
common vertex. Consequently both reds would use the common vertex, giving
$\mathrm{PRR}$ with the two tips.
\item For an interior $y$ owner start from the end next to its long list. Choose a
short contact avoiding a double with the end. At most one short choice uses the
paired edge. Then choose a long $\mathrm{SSR}$ compatible with the short contact
and avoiding the end tip, possible by the property above.
\end{itemize}

With three external contacts the chord gives six points before slack. If any $F$
was used there is strict slack by Section~\ref{sec:release}, otherwise the group
change is $1+1-3<0$. With two chords the two remaining demands each have an
external choice, and one suffices for a strict gain. Three chords already
suffice.

\paragraph{Two blanks and a gate.}

On the path with one chord choose both ends. There are at most three requests
including $\mathrm{P}$. A possible zero slack requires a double since otherwise
Section~\ref{sec:release} applies. That would require the two end contacts to
request a $U$ and its gift. With just those two and $\mathrm{P}$, zero slack
would require the $\mathrm{P}$ gate to be at the doubled donor (the only
zero-slack three-request case above). But the demand using $U$ contains a
terminal of $\mathrm{P}$, contrary to donor avoidance. This gives strict gain.

On the path without a chord choose all four, with at most one $F$ per owner. We
detail the choices needed to make even a score tie impossible.

\begin{itemize}\setlength{\itemsep}{2pt}
\item On a regular side fix an end $\mathrm{SSR}$ and allow every middle tip different
from it. This gives at least two. On a $y$ side (here $y$ as a class label) with
short middle, allow either short choice and choose a compatible long
$\mathrm{SSR}$ at the end. With short end $bx$, use the surviving short contact
of Section~\ref{sec:block}, fixing one change of marking. Its red is at $b$ and
its other edge incident to $x$. Thus \emph{all} long $\mathrm{SSR}$ contacts are
compatible, giving at least two middle tips. The prescription on $cy$ is
symmetric.
\item These prescriptions never request the spine of the $\mathrm{P}$ book. The spine
would have to share $b$ or $c$ with $\mathrm{P}$, so a contact with an external
tip would have to be on the corresponding end and use its terminal as an $F$
endpoint.
\item No double can involve $\mathrm{P}$ and a chosen contact since each owner meets
$\mathrm{P}$. Two middle contacts with different tips cannot request a $U$ and
its gift either. Neither $F$ edge could use $a$ since every edge between the two
$F$ edges is $\mathrm{P}$, whereas $a$ has $\mathrm{S}$ edges to both extras.
Thus both reds would be at $a$ and the two tips joined by $\mathrm{P}$ would give
$\mathrm{PRR}$.
\item If one $F$ is at an end and the other could be in the middle on the opposite
side, choose that opposite side first, avoiding the unique $F$ edge paired with
the fixed end $F$ if one exists. At most one of its two or more middle choices is
lost. Then use the flexibility of the end-$F$ side to get a different middle tip.
This also works when one side uses only $\mathrm{SSR}$ contacts.
\item If the two fixed ends give a double, switch one to its other short contact. On at
least one side that other contact does not request the spine of the $\mathrm{P}$
book, since such a spine would have to contain both $b$ and $c$ to be requested
on both sides, and $bc$ is $\mathrm{P}$. The switch eliminates the double since a
fixed demand cannot use the same $F$ edge twice. Choose a compatible middle
$\mathrm{SSR}$ there first, then the other side has two choices.
\end{itemize}

Thus with $q\le3$ and no doubles we have $s_0\ge1$. Equality for $q=3$ was
excluded by avoiding the $\mathrm{P}$ book's spine. For $q=2$ equality drops a
book and for $q=1$ there is no $F$ contact. The group change in either tie is
negative. This finishes the deterministic blank proof.

\subsection{Eight purchases for a triangle of gates}

Pay the $\ell$ gifts and the regular option edges. It suffices to cover every
$\mathrm{PPP}$ without a gift. Its three gates come from different books since a
repeated book would force a spine or a tip pair already bought. Maintain a list
of these $\mathrm{PPP}$ triangles. When selecting one, remove all still listed
triangles sharing any of its books, covering that whole neighborhood. The
selections have disjoint book sets. Keep all singles, one face per block, the
selections and in each book a page avoiding the selected gate, if any. Thus there
are at most $d$ selections.

For a gate let its mate be the other gate on its page. Two edge-disjoint listed
triangles sharing a book use opposite pages in some common book. Otherwise at
most five shrinks would permit insertion of both for six points. Thus the three
gates of a selection and both opposite-page gates in each of its three books
cover its neighborhood. Shi \cite[Theorem~11.1]{shi} states a $6d$ bound for
triangles across three ordinary books. We give shorter self-contained arguments
reducing these nine edges to eight in general and seven in the absence of a
five-clique, which already leave positive slack on $d$ in
Section~\ref{sec:sum}.

Use the following comparison whenever $xau,xbv$ are listed and $xa,xb$ are mates
in $ab[x,y]$.

\begin{itemize}\setlength{\itemsep}{2pt}
\item If $u=v$, the $\mathrm{PPP}$ triangles share $xu$. This is allowed.
\item If $u\ne v$, the triangles are edge-disjoint. In particular $u\ne b$ and $v\ne a$
because $ab$ is a spine. The required opposite pages cannot be in the first book.
Among the other gates, pairing $xu$ with $bv$ would put $x,b$ together in another
book, forcing $xb$ to be its tip pair, a gift. Likewise $au,xv$ would force $xa$
to be a gift.
\item Hence either $xu,xv$ are opposite gates at the spine end $x$ of a book with tips
$u,v$, or $au,bv$ are opposite gates in the book $uv[a,b]$. In the latter case
$a,b$ must be its tips since the edge $ab$ already belongs to the first book. The
two possibilities may coexist.
\end{itemize}

\paragraph{When the tips of another book are $a,b$.}

First suppose the last possibility $uv[a,b]$ occurs for some such pair. If $av$
is unused by the current list, select $xbv$ and drop $av$ from its opposite-page
purchases. If $bu$ is unused do the symmetric thing with $xau$. Otherwise both
$av,bu$ are ungifted. The two cross triangles $xav,xbu$ are also still listed.
Indeed their three books are among the books of the original two, all untouched,
and every gate of the cross triangles is ungifted. This uses the full list, even
for triangles already incidentally covered by an option payment. In particular,
an earlier removal of either cross triangle would have removed at least one of
the two triangles being compared, since removal is by books.

Select $xau$. If $xu,xv$ are opposite gates in one book, omit $xa$. To see why,
compare any other $xaw$ with $xbu$, so $w\ne u$. Either $xw$ is on the paid
opposite page to $xu$ or $aw,bu$ occur in $uw[a,b]$. Since $bu$ fixes that book
we have $w=v$, and $xv$ is paid too. If $xu,xv$ are \emph{not} opposite gates in
one book, omit $au$ instead. Compare any other $auw$ with $avx$, now using the
mates $au,av$ of $uv[a,b]$. Either $aw$ is on the paid opposite page to $ax$, or
the book $wx[u,v]$ occurs. The latter would put $xu,xv$ on opposite pages,
excluded in this case. In each omission the chosen triangle still has two
purchased gates. An edge-disjoint neighbor remains covered by an opposite-page
gate.

\paragraph{When this case is absent.}

Now suppose no such tip-pair case occurs at the current step. If any mates are
present use a pair $xa,xb$ as above. For a fixed third vertex $v$ on $xb$, there
is at most one third vertex on $xa$ different from $v$, forced by the opposite
gate at $x$ to $xv$. If $xa$ occurs just once select its triangle and omit $xa$.
Otherwise its third vertices are $v$ and one other $u$. Select $xau$ and omit
$xa$ since $xv$ is purchased. Finally, if no mates are present, each opposite
page has at most one used gate and the cost is at most six. Recompute the list at
every step.

\subsection{Seven purchases in the absence of a five-clique}

The configuration $uv[a,b]$ above gives a five-clique on $x,a,b,u,v$. Thus
different third vertices on mates force the opposite gates $xu,xv$. Mark a listed
gate if its mate is used in the current list. A marked gate $xa$ in the selection
$xau$ can be omitted if we buy all used opposite-page gates and keep at least one
selection gate. Indeed compare with any $xbv$. Every other $xaw$ has $xw$
opposite $xu$ when $v=u$. If $v\ne u$, the opposite gate to $xv$ at $x$ is
uniquely $xu$, so $w=v$ and again $xw$ is opposite $xu$.

Maximize marks in the selection. With two or more omit two for cost at most
seven. With none each opposite page uses at most one gate. With maximum one, if a
mate pair with distinct third vertices exists choose $xau$ in such a pair. Omit
$xa$. The gate $xv$ cannot have a used mate, since $xbv$ already has mark $xb$.
Thus there are at most five used opposite-page gates. Finally if all mate pairs
use equal third vertices, both members of any used mate pair occur only once and
their two triangles share an edge. Replace their two purchases on an opposite
page by this one edge. After omitting the marked selection gate the cost is at
most $2+3$. The omission proof only needs actual coverage of the triangles using
the replaced edges. This proves the $7d$ charge in the $K_5$-free case, including
separated graphs.

\section{Combining the direct bounds}\label{sec:sum}

\begin{proof}[Proof of the graph bounds in Theorem~\ref{th:direct}]
Let $\epsilon/4$ be the difference between the first right side of
\eqref{eq:four} and $\tau$. The preceding sections have proved
\[
\begin{aligned}
 \tau+\sigma+\epsilon/4&\le C_s+3a+3c-k/2-X/4,\\
 \tau&\le E_s+3a+2c+Z-k/2-X/4,\\
 \tau&\le G_s+3a+2c+Z-\ell/2-X/4,\\
 \tau&\le D_s+a+2c+Z+\ell+\rho d.
\end{aligned}
\]
Here $D_s=3s-h+p-y$, taking $y=0$ in the separated proof. The terms $E_s,G_s$
refer to the opening menus in Sections~\ref{sec:light} and~\ref{sec:block}. Every
expectation uses the same preselected family and markings. The deterministic
cover includes all payments for the retirements. We average each cover
separately.

Use $(160,18,53,71)$ in general. The weighted single price is at most $764s$ by
\eqref{eq:single}, books and blocks have coefficient 764, gifts contribute
$89(\ell-2k)/2$, and $142Z-231X/4\le-125Z/4$. With separation use $(58,4,23,27)$,
giving coefficient 282, gift term $31(\ell-2k)/2$ and $54Z-85X/4\le-39Z/4$.
Therefore
\[
\begin{aligned}
1208\tau+160\epsilon+640\sigma+784d+125Z&\le3056\nu,\\
448\tau+58\epsilon+232\sigma+372d+39Z&\le1128\nu\quad\text{(separated)}.
\end{aligned}
\]
Without a five-clique $784$ increases to $1068$. If $\nu>0$, positive $d$
suffices for strictness. Otherwise $\tau<3\nu$ by these rows, and the constant
coloring has positive probability and buys at least $3s+5a+6c\ge3\nu$ in $C$.
Every outcome covers, so $\epsilon>0$. Divide by eight and use integrality for
the claimed strict inequalities.
\end{proof}

\subsection{Sharpness after combining the single charges}

The following scalar examples use \eqref{eq:single} alone for the single
accounts. Unlisted quantities vanish, including both slack terms. The multipliers
above and equality of all prices certify the optima of this relaxation. No graph
realization is claimed.

\begin{center}
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
Scope & $s$ & $c$ & $C_s$ & $E_s=G_s=D_s$ & $\nu$ & Each price\\
\midrule
general and $K_5$-free & 160 & 142 & 338 & 480 & 302 & 764\\
separated & 58 & 54 & 120 & 174 & 112 & 282\\
\bottomrule
\end{tabular}
\end{center}
\subsection{What prevents a factor of five halves?}\label{sec:limits}

The preceding examples give exact optima for the two compressed
systems with the chosen weights. Varying the weights asks a different
question. Keep the normalization $e+g=w=(1-e)/2$, $J=g/2$ and the
same local allowances. Equating the single, book and block
coefficients gives the factor
\[
                       R(e)=2+\frac1{2-e}.
\]
Indeed the sum of weights is $1+2w=2-e$ and the block coefficient
is $3+4w$. To reach $5/2$ one would need $e=0$.

In general a reserved lone distinct entry starts with
$(1/2+e)/2$ toward $H(2)=3/8$. The guaranteed opening at an
unrestricted key with a guard gives slack
\[
             e/4+g/8-(1/4-e)/2=(9e-1)/16 .
\]
Thus this test requires $e\ge1/9$. Under separation, three pure long
entries grouped at a restricted key without a guard (Section~\ref{sec:lightsep})
require
\[
             \frac{7}{16}=H(3)\le 3e+\frac{w}{2}=\frac14+\frac{11e}{4},
\]
with slack $(44e-3)/16$. It requires $e\ge3/44$. Since $R$ is increasing,
the exact thresholds of the two tests are $R(1/9)=43/17$ and
$R(3/44)=214/85$. The distances from our bounds are
\[
 \frac{382}{151}-\frac{43}{17}=\frac1{2567},\qquad
 \frac{141}{56}-\frac{214}{85}=\frac1{4760}.
\]
At $e=0$ the deficits are $1/16$ and $3/16$, respectively.
These are necessary tests for this allocation. We do not claim
that every other estimate holds at either threshold, or that any
graph realizes the costs independently.

\section{Matching vertices inside disjoint four-cliques}\label{sec:vertex}

We turn to Theorem~\ref{th:matched}. Assume throughout this section
that distinct four-cliques have disjoint vertex sets. Optimize
$3s+4a+5c$ with the same two tie-breaks as in
Section~\ref{sec:release}, but fix every spine. Recompute all
contacts, using only $\mathrm{SSR}$ and $\mathrm{SPR}$. We use
local counts $h,p,q,\ell,u,v$ for this proof. Its two covers
will share a choice of which single edges may cross unpaid.
The disjointness hypothesis will let us impose opposite colors
simultaneously within all four-cliques.

The red exclusions of Section~\ref{sec:release} with no marks
apply. A block release costs one and a tie reducing $c$ is
impossible. After removing owners, count disjoint contacts as follows. An
$\mathrm{SSR}$ between removed owners earns three. An $\mathrm{SSR}$ on a
surviving single attaches as a new page for one. For $r\ge2$ hits on one survivor
replace it by those triangles for $3r-3>r$. At an intact book, insert the $r$
hitting $\mathrm{SPR}$ contacts for $3r$ after shrinking for one if all hits are
on one page and dropping for four otherwise. This nets at least $r$. The only
equality is two hits on opposite pages. In this case the old spine and the mate
of either hit let us extend one inserted triangle for a further point. At a page
already freed, another unused gate costs nothing to release.

No owner admits three disjoint contacts, one per demand. Removing it would
recover at least its three points. At equality the book tie is excluded above and
three ordinary attachments decrease group count. For an owner contained in no
four-clique, contacts on different demands are disjoint, since an intersecting
pair would have a tip seeing the whole owner. Hence there are at most two
contacted demands there. For an internal owner there is only one possible common
outside tip by vertex disjointness of four-cliques. Two of the edges from it to
the owner cannot both be red by $\mathrm{SRR}$. Thus any collision is on the same
red edge. If all three demands have contacts, two lists must consist solely of
contacts using that red edge. Otherwise one can choose three disjoint contacts,
avoiding the collision on at least one of the two affected demands.

We use these observations twice. In the deterministic cover we
want to leave one edge of a single unpaid. In the random cut we
want to leave a different edge unpaid when it crosses. The next
definition identifies the singles for which we can coordinate the
two choices by switching a book.

\subsection{Choosing the strong singles}

Declare a single strong when it satisfies all the following tests.

\begin{itemize}\setlength{\itemsep}{2pt}
\item It lies in no four-clique, and none of its edges is the tip pair of a book.
\item It has two contacted demands, each with two contacts whose tips are nonadjacent.
\item Its uncontacted edge, the \emph{blank}, is not in an $\mathrm{SPP}$ triangle
inside a four-clique that contains an entire book page.
\end{itemize}

All other singles are weak. Let $h$ count strong singles.
A strong owner meets each book at most once, since otherwise it
contains the tip pair. It meets a block at most once.

An \emph{option} is an $\mathrm{SPP}$ on a strong blank. It uses two different
books. Call its owner active. To pay for the options we shall
select demands that can be left unpaid when crossing. The main
difficulty is to preserve the contacts of a second owner while
changing the first.

\subsection{What the deterministic base leaves}

\begin{lemma}[Deterministic base]\label{lem:base}
Buy every spine, all edges of weak singles and the two nonblank
demands of every strong single. Only internal block faces,
$\mathrm{PPP}$ triangles and options can remain.
\end{lemma}
\begin{proof}
Indeed, no red triangle survives. A surviving noninternal triangle with a
$\mathrm{K}$ edge and no blank takes one edge from each of three groups. A
repeated book would have its tip pair in a block, contradicting disjointness of
four-cliques. Three releases and insertion tie with fewer blocks.

For one blank $ab$ of $abx$ and at least one $\mathrm{K}$ edge, remove the owner,
release the other two edges and insert the triangle. The deficit is two. Each of
$ax,bx$ supplies a contact. If a gate was released, avoid its opposite page. Only
the demand at the gate terminal can see that book, and at most one contact uses
its opposite page there. The contacts are disjoint, miss the inserted triangle,
and return at least two. A tie lowers $c$.

It remains to exclude three blanks on $abc$, or two blanks $ab,ac$ with $bc$ a
gate or $\mathrm{K}$ edge. Delete their owners, release $bc$ if necessary, and
insert $abc$. The deficits are six and four respectively. The remaining demands
form the cycle $a,x,b,y,c,z,a$ for owners $abx,bcy,caz$, or the path $b,x,a,y,c$
for $abx,acy$. The extra vertices are distinct and outside $abc$ by
edge-disjointness. An extra cannot see the opposing terminal, since that would
put its owner inside a four-clique.

Thus the only contacts within this frame are chords joining two extras at a
common terminal, for example $axy$ with $xy$ red. Take all such contacts. They
use disjoint demand pairs and distinct chords. In the path avoid the opposite
page if $bc$ is a gate. At most one choice is lost, only at the endpoint that is
a spine end. The remaining demands have external tips, at least two per list
except possibly this shortened end. Choose distinct tips on consecutive demands,
greedily from the shortened end on its path or arbitrarily from an end of any
other path. On an unbroken even cycle restrict each list to two tips. If
identical, alternate. Otherwise start with a tip absent from the preceding list
and proceed greedily. Nonincident demands cannot clash through external tips.

With $m=6$ or $4$ and $r$ chords the return is at least $3r+m-2r=m+r$. Equality
either lowers $c$ or requires only ordinary attachments by the fixed-spine
exchange, leaving fewer groups. This proves the assertion.
\end{proof}

\subsection{Switching at an option}

\emph{Attachments for an option.} Write $J=abz$ on the blank of $A=abx$. Its
gates $az,bz$ belong to books $B_a,B_b$. Each of $ax,bx$ has an $\mathrm{SSR}$
contact. Moreover any $\mathrm{SPR}$ on $ax$ must use an opposite-page gate of
$B_a$ incident to $a$, and symmetrically at $b$.

To prove this, replace $A$ by $J$ and shrink the two books. We need two points.
On each of $ax,bx$ use an $\mathrm{SSR}$ if possible, otherwise choose an
$\mathrm{SPR}$ avoiding the two opposite pages. This is possible because each
book meets $A$ only at its own terminal and can offer at most one opposite gate
there. An $\mathrm{SPR}$ would give a strict gain unless both use opposite pages
of a single outside book, a tie excluded in the fixed-spine exchange. Thus each
list offers $\mathrm{SSR}$. Now test any $\mathrm{SPR}$ with an $\mathrm{SSR}$ on
the other demand. Unless it uses the specified opposite gate we again gain
strictly. There is at most one such $\mathrm{SPR}$ per demand, and there cannot
be one on both, since the two $\mathrm{SPR}$ contacts alone would replace $A$
after two shrinks for a net gain of one.

Using an $\mathrm{SSR}$ on each demand, their partner singles are distinct or the
return exceeds two. The exchange ties both score and group count. The unused gate
on each hit page turns red. We call this operation the switch at $J$.

\begin{lemma}[One gate per page]\label{lem:page}
At most one gate on any page occurs in options.
\end{lemma}
\begin{proof}
Suppose $J,J'$ use the two gates, with owners $A,A'$. The owners differ. A common
owner could meet the page only at the common gate endpoint, and the two tips over
its blank would be the adjacent spine ends. This would be an internal option in a
four-clique containing the page, excluded by the strong-single test. We show how
to switch at $J$ while keeping $A'$ and at least one contact on each of its two
nonblank demands.

First choose attachments avoiding $A'$. For disjoint owners this is automatic.
Consider the common gate endpoint $v$.

\begin{itemize}\setlength{\itemsep}{2pt}
\item If $v$ lies on both blanks it is the book tip. The demand there in $A$ has at
least two $\mathrm{SSR}$ choices, since no opposite gate is incident there. Use
two with nonadjacent tips. At most one hits $A'$ since two would have adjacent
tips in $A'$. The other demand cannot hit $A'$.
\item If $v$ is off both blanks, their endpoints are all gate neighbors of $v$. The
blanks are vertex-disjoint. A shared endpoint would give two adjacent tips over
the same gate, namely the two spine ends. This would again put an option in a
four-clique containing the page. Neither owner's extra vertex sees $v$ since the
corresponding strong owner lies in no four-clique. Thus the owners can meet only
at their common extra. An $\mathrm{SSR}$ there between them would give a red edge
between gate neighbors, forbidden by $\mathrm{PPR}$.
\item In the mixed case label the two triangles $abz,zct$ with blanks $ab,zc$, page
gates $az,zt$ and spine $at$, interchanging their names if necessary. Neither $a$ nor $b$ belongs to the second owner since $za,zb$ are gates.
The first extra $x$ is nonadjacent to $z$ (otherwise $abxz$ is a four-clique),
whereas both other vertices of $A'$ see $z$, so the owners are vertex-disjoint.
\end{itemize}

For an attachment on $ij$ with tip $u$ the two edges $iu,ju$ become a spine and a
consumed red in some order. A contact of $A'$ can be lost only by using one of
these two edges for some attachment. In fact its old red otherwise survives, and
its partner stays $\mathrm{S}$ or $\mathrm{P}$, possibly interchanged, or turns
red, which would give $\mathrm{SRR}$.

For disjoint owners any loss therefore requires a tip in $A$. Of the fixed two
nonadjacent tips on each demand of the other owner, at most one lies in the first
owner. If the owners meet at $v_0$, neither chosen tip is in $A'$. On a demand
through $v_0$ it would hit $A'$ and on a demand avoiding $v_0$ it would see all
of $A$. Only the edges from $v_0$ to chosen tips can cause losses. When $v_0$ is
a blank endpoint there is just one such edge.

If $v_0$ is the common extra, both attachments go through it. One has at least
two $\mathrm{SSR}$ choices since at most one demand has an $\mathrm{SPR}$. Fix
the other attachment first. Its tip can cost a contact on at most one demand of
$A'$ since the corresponding strong owner lies in no four-clique. If that list
has size two, avoid its other tip with the flexible attachment. Larger lists
tolerate two losses. This proves persistence in every case.

Now $J'$ has a red gate. Its other gate is red, $\mathrm{S}$ or $\mathrm{P}$
since a new spine was previously $\mathrm{S}$. This gives $\mathrm{SRR}$ or a
third contact demand of $A'$, impossible in the tied optimum. This proves the
page lemma.
\end{proof}

\subsection{Selecting demands and paying for options}

Call two active owners neighbors if there is an $\mathrm{SSR}$ between them. For
each active $A$ let $\mathcal P_A$ be its nonempty set of option pairs. These
form a bipartite graph on books, with the two parts given by the endpoints of the
blank. Indeed a book cannot meet the owner twice.

\begin{lemma}[Intersecting book pairs]\label{lem:intersection}
If $A,A'$ are neighbors, every pair in $\mathcal P_A$ meets every pair in
$\mathcal P_{A'}$. There is also a one-book version. If one demand of $A$ has an
$\mathrm{SPR}$ at book $B$ and its \emph{other} demand has an $\mathrm{SSR}$ to $A'$,
then every pair of $A'$ contains $B$.
\end{lemma}
\begin{proof}
For the first assertion suppose options $J,J'$ have disjoint pairs. For the
second, fix the $\mathrm{SPR}$ at $A$ in place of choosing $J$ and suppose $J'$
avoids $B$. Denote the joining $\mathrm{SSR}$ by $K$. Delete $A,A'$ and insert
$K$. We are down three points. There remains one nonblank demand on each owner,
say $e,e'$.

If there is a contact between $e,e'$, use that $\mathrm{SSR}$ and insert $J'$
after two shrinks. This earns four points. The two $\mathrm{SSR}$ contacts are
disjoint by the distinct-demand observation, and $J'$ uses only the blank and
gates. This works even in the one-book version.

Otherwise choose a contact on $e$, the fixed $\mathrm{SPR}$ in the one-book
version. Choose a disjoint contact on $e'$. Indeed the first triangle avoids $e'$
by the case split. Fix two contacts on $e'$ with nonadjacent tips. Meeting both
off their common edge would require the missing tip pair, since a triangle
through both ends of the demand contains the demand itself. Both chosen contacts
avoid $K$, each by the distinct demands of its own single. Neither can use a
blank. An $\mathrm{SSR}$ therefore hits an outside single.

On each side take the following action.

\begin{itemize}\setlength{\itemsep}{2pt}
\item For an $\mathrm{SSR}$, attach it for one point and insert that side's option
after two shrinks for one more.
\item For an $\mathrm{SPR}$, skip that side's option and insert the $\mathrm{SPR}$
after one shrink for two points. Its book belongs to that side's pair by the
attachment lemma, or is the prescribed $B$.
\end{itemize}

The two sets of book charges are disjoint. The only possible common outside
partner is a single hit twice, which gives a strict bonus by the fixed-spine
exchange. The four points exceed the three needed. This proves both assertions.
\end{proof}

\begin{lemma}[Selection]\label{lem:select}
There is a cover of the options by $p$ edges and a set $Q$ of
$q$ nonblank strong demands with $p\le h$ and $p\le2q$.
No $\mathrm{SPR}$ meets $Q$ and no $\mathrm{SSR}$ uses two edges of $Q$.
\end{lemma}
\begin{proof}
Here meeting $Q$ means using a demand in it. We construct the two objects
together. A book costs at most two edges to cover all options touching it by the
page lemma. Initially all active owners are present. Retiring an owner means
covering \emph{all} its options and removing it from consideration.

\emph{First step.} While some present owner $A$ has an $\mathrm{SPR}$, let $B$ be
its book. Select only the other nonblank demand of $A$ for $Q$. It has no
$\mathrm{SPR}$. Retire $A$ and every present owner joined to this demand by an
$\mathrm{SSR}$. Every option retired touches $B$, by the attachment and
intersection lemmas, so pay at most two gates.

\emph{Second step.} If a present owner has no two book-disjoint options, its
pairs have a common book. Indeed two distinct intersecting pairs form a two-edge
path and a pair avoiding their shared book would close a triangle in a bipartite
graph. A single pair is immediate. Take any one pair of this owner. Select both
nonblank demands and retire this owner and all its present neighbors. The owner's
own options hit the fixed pair by the common book. The neighbors' options hit it
by the intersection lemma. Pay at most four gates. Repeat until no such owner
remains. Options are always the original ones, even if already covered.

\emph{Remaining components.} Form the neighbor graph of the remaining owners.
Each has two disjoint pairs, which we fix as a matching. For adjacent owners,
both pairs of either matching have to meet both pairs of the other. Thus the
matchings are different perfect matchings on the same four books. Throughout a
connected component with an edge the four books are consequently fixed. Every
further pair lies there too, since it must meet both pairs at a neighbor.

For an isolated owner buy its blank and select both demands. If a component with
an edge is a clique, it has at most three vertices, one per perfect matching. Buy
all its blanks and select both demands of one owner. In a nonclique component
select both demands of two nonadjacent owners. Eight gates of the four books
suffice for the entire component.

No earlier selected demand has an $\mathrm{SSR}$ to a later selected demand, by
the retirement rules. Two demands on one owner cannot occur together in an
$\mathrm{SSR}$. The component choices preserve independence, and none of the
selected edges has an $\mathrm{SPR}$. The payment in every step is at most twice
the number of selected demands. If cheaper, discard the constructed cover and use
the active blanks, leaving $Q$ unchanged. This proves the lemma.
\end{proof}

\subsection{The deterministic cover inequality}

We partition the weak singles into two classes of sizes $u,v$
below. The deterministic price uses only their sum.

Let $\ell$ count books whose tip pair is a gate. Buy these $\ell$ tip pairs for
the deterministic cover. Every remaining $\mathrm{PPP}$ uses three different
books. Choose a maximal collection of $t$ such $\mathrm{PPP}$ triangles with
pairwise disjoint book sets. Keeping all singles, a block face per block, one
page per book avoiding the chosen gates and the chosen triples proves $t\le d$.

Buy the three edges of each selected triangle and both opposite-page gates for
each of its three books. A missed $\mathrm{PPP}$ must share a book with some
selected one. In every shared book it uses a different gate on the same page. The
triangles are disjoint, and shrinking at most five books lets us insert both for
six points. This is impossible. With the purchases of Lemma~\ref{lem:select} and
an opposite pair per block, Lemma~\ref{lem:base} gives
\[
      \tau\le 2h+3(u+v)+a+2c+9t+p+\ell.                 \tag{D}
\]
\subsection{Matching vertices inside the cliques}

Choose pairs only within four-cliques, by the rules below. A matched pair is
colored oppositely, with its orientation fair and independent of all other pairs
and singletons. All other edges have monochromatic probability $1/2$. A contact
whose red is matched cannot be missed by the monochromatic purchases. We ignore
such contacts in the cut accounts only.

\begin{itemize}\setlength{\itemsep}{2pt}
\item In each block match two opposite edges.
\item If a four-clique other than a block contains a single, this is its only internal
single. If all three demands carry contacts, match the red edge common to the two
colliding lists. At most one demand remains contacted. If exactly two carry
contacts, match the blank. In other cases do nothing.
\item In a clique consisting of a book and its tip pair of type $\mathrm{S}$ or
$\mathrm{P}$, match two opposite gates. A $\mathrm{B}$ tip pair needs no purchase
or special matching.
\item In any other clique mark the $\mathrm{S}$ edges for which \emph{both} internal
triangles are contacts. If any are marked, match a red edge that lies in a
contact on every marked edge.
\item Finally, in a clique containing a page and internal $\mathrm{SPP}$ triangles with
uncontacted $\mathrm{S}$ edges, match one of those $\mathrm{S}$ edges.
\end{itemize}

To check the fourth rule, consider the following finite test. Label the six edges
$\mathrm{S}$,$\mathrm{P}$,$\mathrm{B}$,$\mathrm{R}$. Reject a labeling if a face
with $\mathrm{R}$ and without $\mathrm{B}$ lacks $\mathrm{S}$ or has red count
different from one. Of the 2,356 remaining labelings 117 have marked edges. All
have a common red choice. One direct argument is that for a marked edge $ab$ the
other vertices $x,y$ give one red each in $\{ax,bx\}$ and $\{ay,by\}$. If they
meet, say at $a$, then $xy$ must be $\mathrm{B}$. There is no other red and any
other marked edge must see both reds. If disjoint, say $ax,by$, a third red $xy$
would force both $ay,bx$ to be $\mathrm{B}$, impossible for the contacts. Again
every marked edge sees both. In a clique with an internal single there is at most
one red, and a book with its tip pair has none. A page and an internal
$\mathrm{SPP}$ together use five nonred edges and leave at most two $\mathrm{S}$
edges, each outside the page. If this clique is a book with $\mathrm{S}$ tip pair
the third rule already pays for the one possible $\mathrm{S}$ edge. Two distinct
books cannot both be contained in one four-clique as their supports are disjoint.
The rules therefore have no conflicting obligations.

On a demand of an owner contained in no four-clique that fails the
nonadjacent-tip test, either there is only one contact, or the tips
are pairwise adjacent. In the first case the owner cannot be
exceptional. In the second case there are exactly two tips, since
three would produce intersecting four-cliques; the fourth matching
rule then eliminates at least one contact on that demand. After
ignoring the contacts on matched reds, put into $u$ all weak singles
with at most one contacted demand and into $v$ the rest. Every member of $v$ has two contacted
demands. Call it exceptional if both still have at least two contacts. Every
exceptional owner is accounted for by one of the following discounts.

\begin{itemize}\setlength{\itemsep}{2pt}
\item An internal owner has a matched blank. This saves $1/2$.
\item A book with an $\mathrm{S}$ tip pair has two matched gates. These save at least
$1/2$ together after repairs, as shown below, for at most one owner.
\item The last matching rule saves $1/2$ on one blank for at most two owners.
\end{itemize}

Owners can be assigned to any one applicable discount. The total is at least
$1/4$ per exceptional owner. Independently, the books counted by $\ell$ save at
least $1/2$ each.

\subsection{Cost of the matched coloring}

\begin{proof}[Proof of the matched bound]

Buy all spines and monochromatic $\mathrm{S}$, $\mathrm{P}$, $\mathrm{K}$. Also
buy every nonblank strong demand outside $Q$ and one busiest remaining weak
demand per weak owner, even when crossing. For an owner with no remaining contacts, choose an unmatched edge of
the single, which exists since a matching uses at most one edge of a
triangle. Buy both contacted demands for an exceptional owner.
There are no other contacts to repair except those involving a secondary demand
at an ordinary member of $v$, by the two conditions on $Q$. Such a demand has one
remaining contact.

A repair is needed only if both nonred edges cross. On three independently
colored vertices this costs at most $1/4$ in expectation. Matched $\mathrm{S}$
edges are uncontacted blanks. If the red is matched the charge is zero. For a
matched gate with $r$ such obligations, buy it once if any repair is necessary.
For $r=1$ the probability is $1/2$, since the other edge is unmatched. For $r=2$
the two tips lie outside the clique and are nonadjacent by disjointness of
four-cliques, hence are not matched to each other, giving probability $3/4$. For
$r\ge 3$ a unit suffices. Thus in every case the extra above $r/4$ is at most
$1/4$ per matched gate. Its initial saving was $1/2$. This proves the gate
discounts without assuming independence across different triangles.

Initially the price is $3a+3s/2+2c$ before the nonblock discounts. Crossing
purchases add at most $(2h-q+u+v)/2$. Each member of $v$ costs at most another
$1/4$ after the exceptional discounts. Hence
\[
       4\tau+2q+2\ell\le10h+8u+9v+12a+8c.             \tag{C}
\]
Twice (C) plus three times (D), using $\nu=h+u+v+a+c+d$, gives
\[
 11\tau+27(d-t)+2u+(h-p)+2(2q-p)+5c+\ell\le27\nu.
\]
All the correction terms are nonnegative by $t\le d$ and Lemma~\ref{lem:select}. This proves
the first assertion of Theorem~\ref{th:matched}, since $s=h+u+v$.
\end{proof}

\section{Many blocks on few vertices}\label{sec:layers}

The matched cut works because we can choose pairs independently in
different four-cliques. It is natural to seek a weaker saving by
matching just a positive fraction of the blocks. We show that this
can fail even if all six edges of every block participate in external
triangles. We use the progression-free construction principle of
Ruzsa and Szemer\'edi \cite{rs}. Our purposes require only a growing
number of slopes, so powers of a fixed base suffice in place of a
dense progression-free set as in Behrend \cite{behrend}.

\begin{proof}[Proof of the construction in Theorem~\ref{th:matched}]
Start with a central four-clique (Figure~\ref{fig:layers}). For each of its six edges $ab$
add three fresh vertices $x,y,z$ and the edges of $axy,bxz$.
The resulting graph has 22 vertices. Its triangles are the four
central faces, the twelve added triangles and the six triangles
$abx$. Indeed the only edges out of each new triple go to its two
designated terminals, and only $x$ sees both.

The central block and twelve added singles score $5+12\cdot3=41$.
An object using the external triangle $abx$ as a single or page
scores at most four and prevents either added triangle on that
triple from being a separate object. Replace it by both added
singles for a strict gain. This works also if its other page is
central. After excluding such objects, each added triangle is
available as a single, and the most the central clique can contribute
is five. Thus the displayed family is optimal.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[panel] at (2.45,3.5) {One of six attachments};
\coordinate (a) at (1.42,2.38);
\coordinate (b) at (3.48,2.38);
\coordinate (x) at (2.45,.68);
\coordinate (y) at (.36,.68);
\coordinate (z) at (4.54,.68);
\coordinate (u) at (1.42,3.04);
\coordinate (v) at (3.48,3.04);
\draw[ink] (a)--(u)--(v)--(b)--(u) (a)--(v);
\draw[spine] (a)--(b);
\draw[single] (a)--(x)--(y)--cycle;
\draw[gate] (b)--(x)--(z)--cycle;
\foreach \p in {a,b,x,y,z,u,v}{\node[pt] at (\p) {};}
\node[left] at (a) {$a$};\node[right] at (b) {$b$};
\foreach \p in {x,y,z}{\node[below] at (\p) {$\p$};}
\begin{scope}[shift={(6.02,0)}]
\node[panel] at (3.85,3.5) {Two copies among the 22 layers};
\foreach \i in {0,...,5}{
 \draw[ink!24] (1.03*\i,.45)--(1.03*\i,3.12);
 \node[below,tag] at (1.03*\i,.42) {$\i$};}
\node[tag] at (6.15,.15) {$\cdots$};
\node[tag] at (7.18,.15) {$21$};
\draw[ink!24] (7.18,.45)--(7.18,3.12);
\draw[single] (0,1.49)--(5.15,1.59);
\draw[gate] (0,.61)--(5.15,2.91);
\foreach \i in {0,...,5}{
 \fill[blueink] (1.03*\i,1.49+.02*\i) circle (1.8pt);
 \fill[sea] (1.03*\i,.61+.46*\i) circle (1.8pt);}
\draw[clay,thick] (2.06,1.53) circle (4pt);
\node[right,sea] at (5.25,2.91) {$56+23i$};
\node[right,blueink] at (5.25,1.59) {$100+i$};
\node[tag,anchor=west] at (2.25,.85) {$(2,102)$};
\draw[clay,-{Stealth}] (2.4,.96)--(2.14,1.37);
\end{scope}
\end{tikzpicture}
\caption{Left, two added singles force an optimal family to leave
the central edge $ab$ to the block. Right, the lines index copies,
not graph edges. These copies meet only in layer two. Each extends
through layer 21.}
\label{fig:layers}
\end{figure}

Number the template vertices by layers $0,\ldots,21$.
For $q\ge1$ set $N=23^q$. For each $1\le x\le N$ and each
$m\in\{1,23,\ldots,23^{q-1}\}$ place a copy with vertices
\[
                         (i,x+im),\quad 0\le i\le21 .
\]
Take the union of the copied edges. Two common vertices determine
the same slope and intercept, so distinct copies share at most
one vertex.

A triangle has three different layers. If the successive gaps
are $a,b$, the slopes of the two short edges and the long edge obey
\[
                       a m_1+b m_2=(a+b)m_3 .
\]
Since $a+b\le21$, the left side has no carry in base 23. It must
have just one occupied digit, whence $m_1=m_2=m_3$. The common
vertices then force equal intercepts. Every triangle lies in one
copy. The same holds for every book and four-clique, since their
faces are connected by shared edges.

The optimum therefore adds over copies. There are precisely $c=Nq$
four-cliques, pairwise edge-disjoint. Each layer uses fewer than
$2N$ vertices, since $im\le21N/23$. Even a matching among all
edges has size less than $22N$, and $22N/c=22/q$ tends to zero.
\end{proof}

Consequently a bounded saving per matched block edge cannot by itself
replace $3c$ by $(3-\delta)c$ for any fixed $\delta>0$.
This leaves open other ways to color overlapping blocks or to use
their external triangles. The construction makes no assertion of
sharpness for $\tau/\nu$.

\section{Verification scope}\label{sec:checks}

\paragraph{Formal proof.}
The Lean~4 development for Theorem~\ref{th:lean} has 2,682 lines
in 28 modules, including its root import. It starts with
\code{SimpleGraph V} on a finite type, with decidable equality and
adjacency. Triangles are three-vertex cliques. Edges are unordered
pairs of distinct vertices. A cover is a subset of the graph edges
meeting each triangle, and a packing is a family of triangles with
pairwise disjoint edge sets. The library proves attainment of both
integral optima. The main declarations in the namespace \code{Tuza} are
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Declaration & Conclusion\\
\midrule
\code{allgraphs_tuza_below_8_3} & $221353\tau\le590274\nu$\\
\code{three_tau_lt_eight_nu} & $0<\nu$ implies $3\tau<8\nu$\\
\code{exists_cover_packing} & Simultaneous optimal witnesses and bound\\
\bottomrule
\end{tabular}
\end{center}
The formal examples give $(\tau,\nu)=(2,1),(4,2),(3,2)$ on
$K_4,K_5,K_5-e$, respectively. The recorded Lean~4.37.1 audit
replayed all 28 modules with \code{leanchecker} and checked the
dependencies of all 507 compiled constants, including private helpers.
The proofs use
neither \code{sorry} nor \code{native_decide}. The only axioms
reported were \code{propext}, \code{Classical.choice} and
\code{Quot.sound}.

\paragraph{Conditional arithmetic.}
A separate kernel replay covers 18 arithmetic declarations for
Theorem~\ref{th:direct}. They include the combinations of the four
prices, the strict conclusions with a positive common denominator,
and implications used in the local accounts. For example, the
general combination assumes the four cover inequalities,
$160C_s+18E_s+53G_s+71D_s\le764s$, $\ell\le2k$ and $3Z\le X$.
The proof that these hypotheses hold for graphs is given here
on paper. Theorem~\ref{th:matched} likewise uses a mathematical
proof of its graph assertions.

\paragraph{Finite replay.}
The accompanying standalone verifier checks the coefficient identities
by integer and rational arithmetic. For Theorem~\ref{th:lean} it
also compares two independent computations of both optima on all
33,868 labeled graphs of orders zero through six, transports witnesses
under permutations, and rejects eight altered tests. For
Theorem~\ref{th:direct} it checks the finite tables, the activation
calculation, the four exchanges under all $7!$ permutations, and
local predictions on 95 specimens with four relabelings apiece.
These examples test selected projections of the coloring arguments.
For Theorem~\ref{th:matched} it checks the matching rules on clique
labels, the matched combination, the template optimum, the digit
patterns and the first two layered graphs. The finite replay is
independent of the Lean environment and does not run the kernel.

\end{document}